\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\definecolor{MidnightBlue}{HTML}{194362}
\definecolor{lake}{HTML}{056B67}
\definecolor{ochre}{HTML}{AB481B}
\definecolor{slate}{HTML}{52607A}
\definecolor{mist}{HTML}{D7EEEB}
\definecolor{amber}{HTML}{FFE5CF}
\definecolor{softblue}{HTML}{E6EEF5}

\title[The sharp $L\log^2 L$ threshold for $k$-Hessian equations]{The sharp \texorpdfstring{$L\log^2 L$}{L log-squared L} threshold for \texorpdfstring{$k$}{k}-Hessian equations}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\subjclass[2020]{Primary 35J60; Secondary 35B65, 35J96}
\keywords{$k$-Hessian equations, Hessian measures, endpoint integrability, Newton tensors}
\hypersetup{pdftitle={The sharp L log-squared L threshold for k-Hessian equations},pdfauthor={Xiyu Hu}}

\begin{document}
\begin{abstract}
For continuous $k$-convex solutions $u$ on $B_2\subset\mathbb R^n$ ($2\le k\le n$) whose full $k$-Hessian measure $\mu_k[u]=f\,dx$ satisfies $0<\lambda\le f\le\Lambda<\infty$, we prove that the distributional Hessian $D^2u$ is locally absolutely continuous and belongs to $L\log^2 L_{\mathrm{loc}}$. The estimate follows from the weighted maximal bound
\[
 \int_{B_{5/4}}\frac{(\mathcal M\Delta u)^2}{T}\,dx\le C(n,k,\|u\|_{L^\infty(B_2)},\lambda,\Lambda),
\]
where $\mathcal M\Delta u$ is the local Hardy--Littlewood maximal density of $\Delta u$ and $T$ is the density of its absolutely continuous part. We obtain this bound by normalizing penalized radial convolution gains by the radius before maximizing and testing differences of consecutive envelopes against the divergence-free Newton tensor.

For every $3\le k\le n$, the logarithmic exponent two is sharp: given any nondecreasing unbounded multiplier $\ell$, there exists a bounded convex solution of $\mu_k[u]=dx$ on $B_2$ whose Hessian fails to integrate $|D^2u|\log^2(2+|D^2u|)\ell(\log(2+|D^2u|))$ on $B_1$, driven by a family of parallel singular segments on sparse scales. We also establish the sharp quantitative rate $[\log(2+\mathcal E^{-1})]^{p-2}$ for strong stability in $L\log^p L$ ($0\le p<2$) and prove that strong convergence in $L\log^2 L$ can fail even along sequences of smooth constant-density solutions.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

What interior integrability of second derivatives survives when the graph of a solution to a fully nonlinear Hessian equation can contain affine line segments? For the real $k$-Hessian equation
\begin{equation}\label{eq:intro-pde}
 \mu_k[u]=f\,dx \qquad \text{in }B_2\subset\mathbb R^n,\qquad 0<\lambda\le f\le\Lambda<\infty,
\end{equation}
where $u\in C(B_2)\cap\Phi^k(B_2)$ is a continuous $k$-convex function in the sense of Trudinger and Wang~\cite{TW97,TW99} and $\mu_k[u]$ is its weak $k$-Hessian measure (normalized so that $\mu_k[u]=\sigma_k(D^2u)\,dx$ for smooth $u$), the regularity theory undergoes a sharp structural transition at $k=3$. When $k=1$, the equation $\Delta u=f$ is linear and Calder\'on--Zygmund theory places $u$ in $W^{2,p}_{\mathrm{loc}}$ for every $p<\infty$. When $k=2$, convex viscosity solutions are smooth for constant density~\cite{Moo21} and $C^2$ for positive Lipschitz densities~\cite{CJTZ26}, and recent work on the full $2$-convex cone yields power-type $W^{2,1+\varepsilon}_{\mathrm{loc}}$ and $C^{1,\alpha}_{\mathrm{loc}}$ estimates~\cite{Lyu26a} (see also~\cite[Section~1]{Lyu26b}). Once $3\le k\le n$, however, already for $\mu_k[u]=dx$ there exist bounded convex solutions containing singular segments whose distributional Hessians lie outside $L^{1+\varepsilon}_{\mathrm{loc}}$ for every $\varepsilon>0$, obtained by adjoining flat coordinates to three-dimensional singular Monge--Amp\`ere examples~\cite{Urb90,Moo15a}.

Without strict convexity, without regularity of the density $f$, and across the full admissible cone $\Phi^k$ rather than merely the convex subclass, the central problem is therefore to determine the precise Orlicz scale above $L^1$ to which $D^2u$ belongs, together with the quantitative stability modulus between two solutions.

Prior work highlights the distinct barriers separating~\eqref{eq:intro-pde} from classical theory. First, for strictly convex Alexandrov solutions of the Monge--Amp\`ere equation ($k=n$) with $0<\lambda\le f\le\Lambda$, Caffarelli's localization and section-normalization theory~\cite{Caf90a,Caf90b} leads to $D^2u\in L\log^m L_{\mathrm{loc}}$ for every finite $m$~\cite{DPF13} and indeed $W^{2,1+\varepsilon}_{\mathrm{loc}}$~\cite{DPFS13,Sch13}. Two independent obstructions prevent that theory from applying here: when $3\le k<n$, the operator $\sigma_k$ is invariant only under $O(n)$ rather than $SL(n)$, so sections cannot be affinely normalized to balls; and even at $k=n$, once strict convexity fails, affine segments defeat every power gain $W^{2,1+\varepsilon}$.

Second, in the absence of strict convexity, geometric methods based on convex sections have succeeded under restrictive hypotheses. For $k=n$, Mooney~\cite{Moo15a,Moo15b} showed that the non-strictly-convex set has vanishing $\mathcal H^{n-1}$ measure and proved a positive logarithmic gain $L(\log L)^\varepsilon$ while ruling out sufficiently large logarithmic powers. In the intermediate range $3\le k<n$, Hu~\cite{Hu26} proved $\mathcal H^{n-1}_{\mathrm{loc}}(\operatorname{Sing} u)=0$ and qualitative $W^{2,1}_{\mathrm{loc}}$ regularity for convex solutions of $\sigma_k(D^2u)=1$ by combining a support-dependent Chou--Wang Pogorelov estimate~\cite{CW01} with John-ellipsoid bounds on the shortest $k$ axes. That route faces two genuine barriers: the Chou--Wang interior estimate differentiates $f^{1/k}$ twice and breaks down completely for measurable $f$, while even for $f\equiv1$ the non-uniformity of local contact radii blocks any quantitative decay rate above a moving curvature threshold.

Third, in a major recent breakthrough, Lyu~\cite{Lyu26b} proved qualitative $W^{2,1}_{\mathrm{loc}}$ regularity for continuous $k$-convex solutions of~\eqref{eq:intro-pde} in the range $3\le k\le n-1$ by purely PDE and measure-theoretic means, avoiding convexity altogether. Lyu's approach introduces penalized envelopes $\max_r (u*\rho_r - u - Pr^2)$ of radial mollifications and pairs them with the Newton tensor. Yet in that unnormalized formulation, differentiating the envelope with respect to the penalty $P$ produces a factor $r^2$, whereas the spatial Hessian of an active branch contains $D^2(u*\rho_r-u)$, leaving an unmatched radius scale and uncontrolled boundary-cutoff errors at each penalty level; consequently, it yields absolute continuity of $D^2u$ without a summable Orlicz modulus.

\medskip
Write $B_r=B_r(0)\subset\mathbb R^n$ and denote the Frobenius norm of a matrix $A$ by $|A|=(\operatorname{tr}(A^T A))^{1/2}$. For a positive Radon measure $\mu$ on $B_2$, define the truncated local maximal function
\[
 \mathcal M\mu(x)=\sup_{0<s\le r_*}\frac{\mu(B_s(x))}{|B_s|},
 \qquad x\in B_{5/4},\qquad r_*=\frac1{256}.
\]
Our first main result identifies the weighted $L^2$ maximal estimate and the $L\log^2 L$ interior integrability bound across the entire admissible class $\Phi^k$.

\begin{theorem}[Admissible $L\log^2 L$ endpoint]\label{thm:endpoint}
Let $2\le k\le n$ and suppose that
\begin{equation}\label{eq:hypotheses}
 u\in C(B_2)\cap\Phi^k(B_2),\qquad
 |u|\le L,\qquad \mu_k[u]=f\,dx,\qquad
 0<\lambda\le f\le\Lambda<\infty \quad\text{a.e.}
\end{equation}
Write $\mu=\Delta u$ and let $T=d\mu_{\mathrm{ac}}/dx$. There exists a constant $C=C(n,k,L,\lambda,\Lambda)$ such that
\begin{equation}\label{eq:max-estimate}
 \int_{B_{5/4}}\frac{(\mathcal M\mu)^2}{T}\,dx\le C .
\end{equation}
Moreover, the full distributional Hessian $D^2u$ is locally absolutely continuous in $B_2$ and satisfies
\begin{equation}\label{eq:l-log2-l}
 \int_{B_1}|D^2u|\log^2(2+|D^2u|)\,dx\le C(n,k,L,\lambda,\Lambda).
\end{equation}
\end{theorem}

\medskip
\noindent\textbf{The core mechanism.}
To see where the exponent two in~\eqref{eq:max-estimate}--\eqref{eq:l-log2-l} originates---and why the argument bypasses both convexity and affine invariance---set $w_r=u*\rho_r-u$ for a smooth radial kernel $\rho$ and compare $w_r/r$ rather than $w_r$ against a linear penalty. Over a finite dyadic family of radii $r_i=2^{-i}r_0$ ($0\le i\le N$), form the penalized envelope
\begin{equation}\label{eq:intro-envelope}
 a_P(x)=\max\left\{0,\max_{0\le i\le N}\left(\frac{w_{r_i}(x)}{r_i}-P r_i\right)\right\},\qquad P\ge0.
\end{equation}
At a point of differentiability with $a_P(x)>0$ and active radius $r=r(P,x)$, we have $-\partial_P a_P=r$, while the spatial second-order expansion of $a_P$ satisfies $(D^2 a_P)_{\mathrm{ac}}\succeq r^{-1}(D^2 u_r - D^2 u)$. Multiplying by $-\partial_P a_P=r$ cancels the radius factor completely. More generally, replacing $r$ in the divisor of~\eqref{eq:intro-envelope} by $r^\beta$ leaves $r^{2-2\beta}$ in this product: for $\beta<1$ the weight degenerates at small scales, while for $\beta>1$ the Lipschitz bound $w_r\le L_0 r$ no longer controls $a_P$ uniformly. Only $\beta=1$ preserves both a uniform envelope bound $0\le a_P\le L_0$ and exact scale cancellation.

For smooth approximations, we contract $(D^2 a_{P_m})_{\mathrm{ac}}$ with the divergence-free Newton tensor $Z=T_{k-1}(D^2 u^\varepsilon)$ and test consecutive envelopes $a=a_{P_m}$, $b=a_{P_{m+1}}$ against a smooth spatial cutoff $\chi=\zeta^2$ through the quadratic weight $H=g(a)-g(b)$ with $g(s)=s+s^2$. Integration by parts rests on the exact telescoping identity
\begin{equation}\label{eq:intro-telescope}
 \langle Da,DH\rangle_Z
 =\tfrac12\big(g'(a)|Da|_Z^2-g'(b)|Db|_Z^2\bigr)
 +\tfrac12 g'(b)|Da-Db|_Z^2+(a-b)|Da|_Z^2,
\end{equation}
where $|\xi|_Z^2=\xi^T Z\xi$. Summing over the mesh $P_m=mh$ telescopes the first pair to a nonpositive boundary contribution, while the nonlinear quadratic term $(a-b)|Da|_Z^2$---which a linear $g$ would lose---absorbs the spatial cutoff error $H\langle Da,D\chi\rangle_Z$ at the cost of a single lower-order mass $\int |D\zeta|^2\operatorname{tr} Z\,dx$ for the entire sum. Whenever an active radius $r$ lies above the smallest scale $r_N$ (which holds for $q_N<P<M_N=\max_i w_{r_i}/r_i^2$), comparison with $r/2$ yields $\Delta u_r\ge cP$, and G\aa rding's hyperbolicity inequality gives $Z:D^2u_r\ge F\,\Delta u_r/T$. Integrating in $P$ produces $\int_{q_N}^{M_N} P\,dP=\frac12(M_N^2-q_N^2)$, yielding~\eqref{eq:max-estimate}. Finally, keeping the singular part $\mu^s$ inside $\mathcal M\mu$ until the end, a dyadic reverse distribution inequality both forces $\mu^s=0$ and upgrades the weighted $L^2$ maximal estimate~\eqref{eq:max-estimate} to the two logarithms in~\eqref{eq:l-log2-l}.

\medskip
Our second main result shows that for $3\le k\le n$ the square of the logarithm in Theorem~\ref{thm:endpoint} cannot be improved by any prescribed unbounded factor, even in the constant-density convex subclass. Write $L_r=\log(1/r)$ for $0<r<1$, $E_r=\{X:\operatorname{dist}(X,E)<r\}$, and let $\Sigma$ denote the set of points where $u$ fails to be locally $C^2$.

\begin{theorem}[Sharpness of the square logarithm]\label{thm:sharpness}
Let $3\le k\le n$ and let $\ell:[0,\infty)\to[1,\infty)$ be any nondecreasing function with $\lim_{t\to\infty}\ell(t)=\infty$. There exists a bounded convex solution $u$ of $\mu_k[u]=dX$ on $B_2\subset\mathbb R^n$, with $D^2u\in L^1_{\mathrm{loc}}(B_2)$, such that for $f=|D^2u|$ in either Frobenius or operator norm,
\begin{align}
 \limsup_{s\to\infty}(\log s)^2\ell(\log s)\int_{B_1\cap\{f>s\}}f\,dX&=\infty,\label{eq:sharp-tail}\\
 \int_{B_1}f\log^2(2+f)\,\ell\big(\log(2+f)\big)\,dX&=\infty.\label{eq:sharp-integral}
\end{align}
Moreover, there exists a compact set $E\subset B_{1/2}\cap\Sigma$ where $u$ is nondifferentiable satisfying
\begin{equation}\label{eq:sharp-tube}
 \limsup_{r\downarrow0}\frac{|E_r|}{r}\,L_r^2\ell(L_r)=\infty.
\end{equation}
\end{theorem}

In particular, choosing $\ell(t)=1+\log(1+t)$ produces a single convex solution of $\mu_k[u]=dX$ that violates $L\log^p L$ integrability for every $p>2$. The construction starts from Mooney's singular lines~\cite[Sections~5--6]{Moo15b}, modifying the barrier so that a full linear corner in one variable propagates along parallel segments indexed by a thin Cantor set $S$ in a second variable, sustained by a curvature profile $D\sim\delta^{-2}$. Balancing the boundary-data budget $\int |S_{e^{-T}}|\,dD(T)<\infty$ against $\ell$ along a sparse sequence of scales achieves~\eqref{eq:sharp-tail}--\eqref{eq:sharp-tube} simultaneously.

\medskip
Our third main result determines the sharp modulus of strong $L\log^p L$ stability below $p=2$ and exhibits the breakdown of compactness at the endpoint $p=2$. Write $\Phi_p(s)=s\log^p(2+s)$ for $s\ge0$.

\begin{theorem}[Stability threshold and failure at the endpoint]\label{thm:stability}
Let $2\le k\le n$, and let $u,v$ satisfy~\eqref{eq:hypotheses} with densities $f,g$ respectively and common bounds $L,\lambda,\Lambda$. Write $A=D^2u$, $B=D^2v$, $T=\operatorname{tr} A$, $U=\operatorname{tr} B$, and
\[
 \mathcal E=\|u-v\|_{L^\infty(B_{7/4})}+\|f-g\|_{L^2(B_{7/4})}^2.
\]
\begin{enumerate}
\item[(i)] There exists $C=C(n,k,L,\lambda,\Lambda)$ such that
\begin{equation}\label{eq:normalized-stability}
 \int_{B_1}\left(|\log T-\log U|^2+\left|\frac AT-\frac BU\right|^2\right)dx\le C\mathcal E.
\end{equation}
\item[(ii)] For every $0\le p<2$ and $0<\mathcal E\le 1/2$, there exists $C_p=C_p(n,k,L,\lambda,\Lambda,p)$ such that
\begin{equation}\label{eq:strong-stability}
 \int_{B_1}\Phi_p(|A-B|)\,dx\le C_p[\log(2+\mathcal E^{-1})]^{p-2},
\end{equation}
and when $\mathcal E=0$ one has $A=B$ a.e.\ on $B_1$.
\item[(iii)] When $3\le k\le n$, the rate in~\eqref{eq:strong-stability} is optimal and compactness fails at $p=2$: there exist uniformly bounded smooth convex solutions $u_j$ of $\sigma_k(D^2u_j)=1$ on $B_{5/2}$ converging uniformly on $B_2$ to a convex solution $u$ of $\mu_k[u]=dx$ such that, writing $H_j=|D^2u_j|$,
\begin{align}
 \lim_{s\to\infty}\sup_j\int_{B_1\cap\{H_j>s\}}\Phi_2(H_j)\,dx&>0,\label{eq:cp-tail}\\
 \limsup_{s\to\infty}\sup_j\log^2(s)\int_{B_1\cap\{H_j>s\}}H_j\,dx&>0,\label{eq:cp-weak}\\
 \liminf_{j\to\infty}\int_{B_1}\Phi_2(|D^2u_j-D^2u|)\,dx&>0.\label{eq:cp-fail}
\end{align}
Furthermore, there exist translations $v_j=u_j(\cdot+h_j)$ on $B_2$ with $0<|h_j|\to0$ such that, setting $\mathcal E_j=\|u_j-v_j\|_{L^\infty(B_{7/4})}>0$, for every $0\le p\le2$ and all sufficiently large $j$,
\begin{equation}\label{eq:cp-optimal}
 \int_{B_1}\Phi_p(|D^2u_j-D^2v_j|)\,dx\ge c_p[\log(2+\mathcal E_j^{-1})]^{p-2}.
\end{equation}
\end{enumerate}
\end{theorem}

Because the Hessians $A$ and $B$ need not commute, the proof of~\eqref{eq:normalized-stability} uses G\aa rding's hyperbolic-polynomial factorization of $\sigma_k(A/f^{1/k}+tB/g^{1/k})$ to bound the relative eigenvalues $\xi_i$ via the midpoint defect $\sigma_k((A+B)/2)-((f^{1/k}+g^{1/k})/2)^k$, which is controlled by $\mathcal E$ via integration by parts against $T_{k-1}$. Comparing translations in~\eqref{eq:normalized-stability} immediately yields Besov regularity of the logarithmic trace and normalized Hessian.

\begin{corollary}[Interior translation regularity]\label{cor:besov}
Let $2\le k\le n$ and suppose $u$ satisfies~\eqref{eq:hypotheses} with constant density. Then $\log\Delta u$ and $D^2u/\Delta u$ belong locally to $B^{1/2}_{2,\infty}(B_2)$; more precisely, for either quantity $Z$,
\[
 \int_{B_1}|Z(x+h)-Z(x)|^2\,dx\le C(n,k,L,\lambda,\Lambda)|h| \qquad (|h|<1/16).
\]
\end{corollary}

\begin{remark}[Necessity of the full measure and positive lower bound]\label{rem:hypotheses}
Both structural assumptions in~\eqref{eq:hypotheses} are essential. The function $u(x)=|x_1|$ belongs to $\Phi^k(B_2)$ and satisfies $\mu_k[u]=0$ for $k\ge2$, yet $\Delta u$ carries a singular measure on $\{x_1=0\}$. Moreover, $v(x)=|x|^2/2+|x_1|$ satisfies
\[
 \mu_k[v]=\binom nk\,dx+2\binom{n-1}{k-1}\mathcal H^{n-1}\!\restriction\{x_1=0\}.
\]
Indeed, smoothing $|x_1|$ and expanding the principal $k$-minors before passing to the weak limit recovers the singular $\mathcal H^{n-1}$ term. Thus prescribing a positive constant \emph{absolutely continuous density} alone would not prevent singular Hessians.
\end{remark}

\medskip
\noindent\textbf{Scope, quantifiers, and remaining obstructions.}
Several boundaries of the present results should be noted explicitly. First, there is no tension between Theorem~\ref{thm:endpoint} and Theorem~\ref{thm:sharpness}: for any \emph{fixed} solution $u$ satisfying~\eqref{eq:hypotheses}, Theorem~\ref{thm:endpoint} forces $\log^2(s)\int_{B_1\cap\{|D^2u|>s\}}|D^2u|\,dx\to0$ as $s\to\infty$, whereas the solution in Theorem~\ref{thm:sharpness} is allowed to depend on the multiplier $\ell$. Second, while Theorem~\ref{thm:endpoint} and Theorem~\ref{thm:stability}(i)--(ii) include $k=2$, our sharpness and non-compactness constructions begin at $k=3$ because the three-dimensional Monge--Amp\`ere core $\det D^2U=1$ embeds into $\sigma_k$ only for $k\ge3$; for $k=2$, positive power gains $W^{2,1+\varepsilon}_{\mathrm{loc}}$ are available~\cite{Lyu26a}. Third, clear structural obstructions separate the Euclidean real equation from natural generalizations: on a general Riemannian manifold, replacing $D^2u$ by $\nabla_g^2u$ breaks the divergence-free identity $\operatorname{div} T_{k-1}=0$ through curvature commutators that destroy the telescoping identity~\eqref{eq:intro-telescope}; for local complex $k$-Hessian equations, the complex Laplacian and operator norms control $\partial\bar\partial u$ without controlling pure real components $\partial\partial u$; and for non-convex $k$-convex solutions, the absence of supporting hyperplanes and convex sections leaves open whether $\mathcal H^{n-1}(\operatorname{Sing} u)=0$ extends from the convex case~\cite{Hu26} to all of $\Phi^k$.

\medskip
\noindent\textbf{Organization of the paper.}
Section~\ref{sec:prelim} establishes the measure decomposition, matrix density identification, G\aa rding relative-eigenvalue inequality, and local mass bounds for the Newton tensor. Section~\ref{sec:max} develops the $1/r$-normalized envelope, the telescoping energy, the passage from smooth approximations to~\eqref{eq:max-estimate}, and the dyadic reverse distribution proof of Theorem~\ref{thm:endpoint}. Section~\ref{sec:sharpness} constructs the barrier and sparse-scale singular solutions proving Theorem~\ref{thm:sharpness}. Section~\ref{sec:stability} proves Theorem~\ref{thm:stability} and Corollary~\ref{cor:besov}. Constants $c,C>0$ may change from line to line and depend only on $n,k,L,\lambda,\Lambda$ unless further dependencies are indicated.

\medskip
\noindent\textbf{Acknowledgments.}
The author thanks Xingchen Zhou for discussions on Jacobi-type inequalities and $(n-1)$-Hessian equations, as well as for looking over an intermediate convex-section manuscript on logarithmic integrability and confirming its correctness with helpful comments. The author also thanks Yasheng Lyu for helpful comments and explanations concerning his work~\cite{Lyu26a,Lyu26b}.

\medskip
\noindent\textbf{AI statement.}
Following the July 2026 preprint~\cite{Hu26}---which relied on convexity and a support-dependent Chou--Wang estimate requiring constant density---the author explored routes toward rough measurable densities and quantitative higher integrability. After late-August 2026 discussions with Xingchen Zhou on a Jacobi-inequality PDE route for the $(n-1)$-Hessian equation in $\mathbb R^n$, exploratory attempts using GPT-6.1 Sol Pro and GPT-6.2 Astra to establish the algebraic inequality needed for general $k$ did not succeed. Motivated by Yasheng Lyu's November 2026 preprint~\cite{Lyu26b} establishing $W^{2,1}_{\mathrm{loc}}$ on $\Phi^k$, the author revisited how far convex-geometric methods could reach; around mid-November 2026, with exploration assistance from GPT-6.2 Astra and GPT-6.2 Astra Pro, the author obtained an intermediate $L(\log L)^\varepsilon$ bound ($\varepsilon<\frac{1}{2(k-2)}$) under convexity by iterating a monotonicity formula in the movable dual slope space associated with contact sets, which still fell short of the sharp exponent and required convexity. Subsequently, in a four-hour exploratory session using GPT-6.3 Astra, a broad family of candidate results was generated, out of which the present sharp $L\log^2 L$ endpoint theorem on $\Phi^k$ and the matching sharpness and stability constructions emerged and were extracted by the author as a standalone manuscript. Initial stylistic polishing was carried out using Gemini~4~Neon, and subsequent structural reorganization, exposition enhancement, schematic diagram design, and line-by-line mathematical and bibliographic auditing were performed with Gemini~4~Hydrogen. AI systems generated most of the manuscript. The author has checked and understood parts of the mathematical argument but has not independently verified the paper in full. The author takes responsibility for the content of this paper.

\section{Measure and matrix preliminaries}\label{sec:prelim}

In this section we collect the external ingredients and self-contained matrix-measure lemmas required throughout the paper: local Lipschitz regularity, matrix-measure decomposition and density identification, and G\aa rding's hyperbolicity inequality for the Newton tensor.

\subsection{Admissible functions, weak continuity, and gradient bounds}\label{subsec:prelim-bg}

Write $\operatorname{Sym}(n)$ for the space of real symmetric $n\times n$ matrices. For $1\le j\le n$, let $\sigma_j(A)$ denote the unnormalized $j$th elementary symmetric function of the eigenvalues of $A\in\operatorname{Sym}(n)$, with $\sigma_0(A)=1$. The open G\aa rding cone of order $k$ is
\[
 \Gamma_k=\{A\in\operatorname{Sym}(n):\sigma_j(A)>0\text{ for }1\le j\le k\},
\]
whose closure is $\overline\Gamma_k=\{A\in\operatorname{Sym}(n):\sigma_j(A)\ge0\text{ for }1\le j\le k\}$. A continuous function $u$ on an open set $\Omega\subset\mathbb R^n$ belongs to the Trudinger--Wang class $\Phi^k(\Omega)$ of $k$-convex functions if every $C^2$ function touching $u$ from above at a point of $\Omega$ has Hessian in $\overline\Gamma_k$ there. For $1\le j\le k$, $\mu_j[u]$ denotes the weak $j$-Hessian Radon measure associated with $u\in\Phi^k(\Omega)$, normalized so that $\mu_j[u]=\sigma_j(D^2u)\,dx$ when $u\in C^2(\Omega)$~\cite{TW97,TW99}. Throughout Sections~\ref{sec:prelim}--\ref{sec:max}, the standing hypotheses~\eqref{eq:hypotheses} will be invoked repeatedly.

We rely on two standard facts from Trudinger and Wang~\cite[Theorem~1.1 and Section~2]{TW99}: if $u_m\to u$ locally uniformly (or in $L^1_{\mathrm{loc}}$) within $\Phi^k(\Omega)$, then $\mu_j[u_m]\rightharpoonup\mu_j[u]$ weakly as Radon measures for every $1\le j\le k$; and if $\eta\ge0$ is a smooth radial mollifier, then $u*\eta$ remains in $\Phi^k$ on the slightly smaller domain where it is defined.

For the interior Lipschitz bound on $B_{31/16}\Subset B_2$ under~\eqref{eq:hypotheses}, two cases occur:
\begin{itemize}
\item If $k=n$, then $u\in\Phi^n(B_2)$ is convex, so comparing slopes with chords to $\partial B_2$ directly yields $\|Du\|_{L^\infty(B_{31/16})}\le 32L$. The same elementary bound holds whenever $u$ is convex, regardless of $k$.
\item If $2\le k<n$, applying the gradient potential estimate of Liu, Ma, and Zang~\cite[Theorem~1.1 and Corollary~1.4]{LMZ26} to the rescaled functions $M^{-1}u(x_0+Ry)$ on $B_1$ with $B_R(x_0)\Subset B_2$ ($R=1/32$) and $M=\|u\|_{L^\infty(B_R(x_0))}+R^2\|f\|_{L^\infty(B_R(x_0))}^{1/k}+\eta$ ($\eta\downarrow0$) yields a uniform interior Lipschitz constant $L_0=L_0(n,k,L,\Lambda)\ge1$ such that
\begin{equation}\label{eq:lipschitz}
 \|Du\|_{L^\infty(B_{31/16})}\le L_0.
\end{equation}
\end{itemize}
Fix once and for all a smooth nonnegative radial mollifier $\phi\in C_c^\infty(B_1)$ with $\int\phi=1$ and $\phi_\varepsilon(z)=\varepsilon^{-n}\phi(z/\varepsilon)$, depending only on $n$.

\subsection{Matrix decomposition and Lebesgue densities}\label{subsec:prelim-matrix}

Following the measure-theoretic framework of~\cite[Section~2.1]{Lyu26b}, we record the structure of the distributional Hessian of a continuous $k$-convex function and identify the Lebesgue density of its Hessian measures before ruling out any singular part.

\begin{lemma}[Matrix domination and density identification]\label{lem:matrix-density}
Let $2\le k\le n$ and $w\in C(B_2)\cap\Phi^k(B_2)$. Then $\mu=\Delta w$ is a positive Radon measure, $Dw\in BV_{\mathrm{loc}}(B_2;\mathbb R^n)$, and the distributional Hessian $D^2w$ is a $\operatorname{Sym}(n)$-valued Radon measure satisfying
\begin{equation}\label{eq:matrix-decomp}
 D^2w=S_w\Delta w,\qquad S_w\in\overline\Gamma_k,\quad \operatorname{tr}S_w=1,\quad |S_w|\le1 \quad \Delta w\text{-a.e.}
\end{equation}
Moreover, for each $1\le j\le k$, the Radon--Nikodym density of the absolutely continuous part $(\mu_j[w])_{\mathrm{ac}}$ satisfies
\begin{equation}\label{eq:ac-density}
 \frac{d(\mu_j[w])_{\mathrm{ac}}}{dx}=\sigma_j\big((D^2w)_{\mathrm{ac}}\big) \qquad\text{Lebesgue-a.e.\ in }B_2,
\end{equation}
where the right-hand side is evaluated at the matrix density $(D^2w)_{\mathrm{ac}}$. In particular, under~\eqref{eq:hypotheses}, setting $A=(D^2u)_{\mathrm{ac}}$ and $T=(\Delta u)_{\mathrm{ac}}$, we have $\sigma_k(A)=f\ge\lambda$ a.e., $A\in\Gamma_k$ a.e., and
\begin{equation}\label{eq:T-lower}
 T=\operatorname{tr}A\ge n\left(\frac{\lambda}{\binom nk}\right)^{1/k}>0 \qquad\text{a.e.\ in }B_2.
\end{equation}
\end{lemma}

\begin{proof}
Since $\overline\Gamma_k\subset\overline\Gamma_1$, $w$ is continuous and subharmonic, so $\Delta w$ is a nonnegative Radon measure and $Dw\in L^1_{\mathrm{loc}}(B_2)$ by the local Newtonian potential decomposition (as the gradient of the fundamental solution is locally integrable). On any ball $B'\Subset B_2$, for small $\delta>0$ the radial mollifications $w^\delta=w*\phi_\delta$ are smooth with $D^2w^\delta\in\overline\Gamma_k\subset\overline\Gamma_2$. Hence $\sigma_2(D^2w^\delta)\ge0$ and
\[
 |D^2w^\delta|^2=(\operatorname{tr} D^2w^\delta)^2-2\sigma_2(D^2w^\delta)\le(\Delta w^\delta)^2.
\]
Since $\Delta w^\delta=(\Delta w)*\phi_\delta$ has uniformly bounded mass on $B'$, weak-$*$ compactness implies that $D^2w$ is a $\operatorname{Sym}(n)$-valued Radon measure with $|D^2w|\le\Delta w$ as measures, and hence $Dw\in BV_{\mathrm{loc}}(B_2;\mathbb R^n)$. By Radon--Nikodym differentiation, $D^2w=S_w\Delta w$ with $\operatorname{tr}S_w=1$ and $|S_w|\le1$ $\Delta w$-a.e. By G\aa rding's hyperbolicity theorem~\cite{Gar59} (recalled in Lemma~\ref{lem:newton} below), $\overline\Gamma_k$ is a closed convex cone in $\operatorname{Sym}(n)$, hence an intersection of countably many closed half-spaces $\{H\in\operatorname{Sym}(n):\langle H,M_m\rangle\ge0\}$ defined by a countable dense subset $\{M_m\}_{m\ge1}$ of its dual cone. Testing $D^2w^\delta\in\overline\Gamma_k$ against nonnegative test functions gives $\langle S_w,M_m\rangle\Delta w=\langle D^2w,M_m\rangle\ge0$ as a measure for each $m$, whence $S_w\in\overline\Gamma_k$ $\Delta w$-a.e., proving~\eqref{eq:matrix-decomp}.

To prove~\eqref{eq:ac-density}, fix a point $x\in B_2$ that is simultaneously a Lebesgue differentiation point of the matrix measure $D^2w$ with density $A=(D^2w)_{\mathrm{ac}}(x)$ and of $\mu_j[w]$ with vanishing Lebesgue density of their singular parts; this holds for Lebesgue-a.e.\ $x\in B_2$. Fix $r_0>0$ with $B_{2r_0}(x)\Subset B_2$, and for $0<r<r_0$ define on $B_{3/2}$
\[
 w_r(y)=r^{-2}w(x+ry),\qquad Q(y)=\tfrac12 y^TAy.
\]
Then $w_r\in C(B_{3/2})\cap\Phi^k(B_{3/2})$ and
\[
 |D^2(w_r-Q)|(B_{3/2})=r^{-n}|D^2w-A\,dx|(B_{3r/2}(x))\longrightarrow0 \qquad (r\downarrow0).
\]
Since $Dw_r\in BV(B_{3/2};\mathbb R^n)$, we may subtract an affine function $\ell_r(y)=c_r+p_r\cdot y$ so that $v_r:=w_r-Q-\ell_r$ and $Dv_r$ both have mean zero on $B_{3/2}$. Applying the $BV$ Poincar\'e inequality to $Dv_r$ and then the $W^{1,1}$ Poincar\'e inequality to $v_r$ gives
\[
 \|w_r-\ell_r-Q\|_{L^1(B_{3/2})}\le C\|D(w_r-\ell_r-Q)\|_{L^1(B_{3/2})}\le C|D^2(w_r-Q)|(B_{3/2})\longrightarrow0.
\]
As $w_r-\ell_r\in C(B_{3/2})\cap\Phi^k(B_{3/2})$, weak continuity under local $L^1$ convergence~\cite[Theorem~1.1]{TW99} implies $\mu_j[w_r-\ell_r]\rightharpoonup\mu_j[Q]=\sigma_j(A)\,dy$ weakly as Radon measures on $B_{3/2}$. Since smooth mollifications satisfy $\mu_j[w_r^\delta-\ell_r]=\mu_j[w_r^\delta]$, weak continuity gives that $\mu_j[w_r-\ell_r]$ is the pushforward of $r^{-n}\mu_j[w]$ under $z\mapsto(z-x)/r$. Because $\overline B_1\subset B_{3/2}$ and Lebesgue measure gives zero mass to $\partial B_1$,
\[
 \frac{d(\mu_j[w])_{\mathrm{ac}}}{dx}(x)
 =\lim_{r\downarrow0}\frac{\mu_j[w](B_r(x))}{|B_r|}
 =\lim_{r\downarrow0}\frac{\mu_j[w_r-\ell_r](B_1)}{|B_1|}
 =\sigma_j(A).
\]
Finally, under~\eqref{eq:hypotheses}, \eqref{eq:ac-density} with $j=k$ gives $\sigma_k(A)=f\ge\lambda$ a.e. Since $A=(S_u)_{\mathrm{ac}}T\in\overline\Gamma_k$ a.e.\ by~\eqref{eq:matrix-decomp} and $\sigma_k(A)>0$, Maclaurin's inequalities on $\overline\Gamma_k$, namely $(\sigma_j(A)/\binom nj)^{1/j}\ge(\sigma_k(A)/\binom nk)^{1/k}$ for $1\le j\le k$, force $\sigma_j(A)>0$ for all $1\le j\le k$ (so $A\in\Gamma_k$) and give~\eqref{eq:T-lower} at $j=1$.
\end{proof}

\subsection{G\aa rding hyperbolicity and the Newton tensor}\label{subsec:prelim-newton}

For $A\in\operatorname{Sym}(n)$ and $1\le j\le n$, define the Newton tensor $T_{j-1}(A)=D\sigma_j(A)$ as a symmetric matrix via $\operatorname{tr}(T_{j-1}(A)H)=D\sigma_j(A)[H]$. In an eigenbasis of $A$ with eigenvalues $\lambda_1,\dots,\lambda_n$, $T_{j-1}(A)$ is diagonal with eigenvalues $\sigma_{j-1}(\lambda|i)$ (the $(j-1)$th elementary symmetric polynomial of the eigenvalues excluding $\lambda_i$), so $\operatorname{tr} T_{j-1}(A)=(n-j+1)\sigma_{j-1}(A)$ and $T_{j-1}(A)\succeq0$ on $\overline\Gamma_j$.

\begin{lemma}[Hyperbolic trace inequality and local mass bounds]\label{lem:newton}
\leavevmode
\begin{enumerate}
\item[(i)] For any $H\in\Gamma_k$ and $Z\in\overline\Gamma_k$,
\begin{equation}\label{eq:newton-ineq}
 D\sigma_k(H)[Z]\ge \sigma_k(H)\frac{\operatorname{tr} Z}{\operatorname{tr} H}.
\end{equation}
\item[(ii)] If $w\in C^3$, then $\sum_{i=1}^n\partial_i T_{j-1}^{ij}(D^2w)=0$ for each $1\le j\le n$. Consequently, for smooth $w\in\Phi^k$ and $\eta\in C_c^\infty$,
\begin{equation}\label{eq:newton-ibp}
 j\int \eta\,\sigma_j(D^2w)\,dx=\int w\,T_{j-1}(D^2w):D^2\eta\,dx \qquad(1\le j\le k).
\end{equation}
\item[(iii)] For every $w\in C(B_2)\cap\Phi^k(B_2)$ with $\|w\|_{L^\infty(B_2)}\le L$ and every $B_r\Subset B_2$, the Hessian measure masses $\mu_j[w](B_r)$ ($1\le j\le k$) are bounded by a constant $C(n,j,r)L^j$ (in fact $C(n,j,r)L$ for fixed $L$, or $C(n,j,r)\max(L,L^j)$).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), writing $\det(A+tI)=\sum_{j=0}^n\sigma_j(A)t^{n-j}$ and differentiating $n-k$ times in $t$ shows that $\sigma_k$ is proportional to $\partial_t^{n-k}|_{t=0}\det(A+tI)$. Since $\det(Z+tI)$ has only real roots in $t$ for $Z\in\operatorname{Sym}(n)$, Rolle's theorem implies that $\sigma_k$ is hyperbolic with respect to $I$, with hyperbolicity cone $\Gamma_k$. By G\aa rding's hyperbolicity theorem~\cite{Gar59}, $\Gamma_k$ is convex, $\sigma_k$ is hyperbolic with respect to every $H\in\Gamma_k$, and $Z+tH\in\Gamma_k$ for all $Z\in\overline\Gamma_k$ and $t>0$. Factor the univariate polynomial
\[
 \sigma_k(Z+tH)=\sigma_k(H)\prod_{i=1}^k(t+\xi_i).
\]
Since $\sigma_k(Z+tH)>0$ for all $t>0$, no root $-\xi_i$ can be positive, so $\xi_i\ge0$ for all $1\le i\le k$. Expanding as $t\to\infty$ gives
\[
 \frac{D\sigma_k(H)[Z]}{\sigma_k(H)}=\sum_{i=1}^k \xi_i\ge \xi_{\max}:=\max_{1\le i\le k}\xi_i.
\]
For $s>\xi_{\max}$, the ray $sH-Z$ lies in $\Gamma_k$ for $s\gg1$ and satisfies $\sigma_k(sH-Z)=\sigma_k(H)\prod_{i=1}^k(s-\xi_i)>0$ for all $s>\xi_{\max}$. Because Maclaurin's inequalities on $\overline\Gamma_k$ force $\partial\Gamma_k\subset\{\sigma_k=0\}$, the ray cannot exit $\Gamma_k$ on $(\xi_{\max},\infty)$. Letting $s\downarrow\xi_{\max}$ yields $\xi_{\max}H-Z\in\overline\Gamma_k\subset\overline\Gamma_1$, so $\xi_{\max}\operatorname{tr} H\ge\operatorname{tr} Z$. Combining this with $\xi_{\max}\le D\sigma_k(H)[Z]/\sigma_k(H)$ gives~\eqref{eq:newton-ineq}.

For~(ii), differentiating a cofactor expansion of $T_{j-1}(D^2w)$ with respect to $x_i$ and summing over $i$ cancels pairwise by symmetry of third derivatives $\partial_i w_{lm}=\partial_l w_{im}$. Euler's identity $T_{j-1}(A):A=j\sigma_j(A)$ and two integrations by parts give~\eqref{eq:newton-ibp}.

For~(iii), choose concentric balls $B_r=B_{r_k}\Subset B_{r_{k-1}}\Subset\cdots\Subset B_{r_0}\Subset B_2$ and smooth cutoffs $0\le\eta_j\le1$ supported in $B_{r_{j-1}}$ with $\eta_j=1$ on $B_{r_j}$. Let $w^\delta=w*\phi_\delta$ for $\delta<\frac12\min_j(r_{j-1}-r_j)$. Since $D^2w^\delta\in\overline\Gamma_k$, we have $0\preceq T_{j-1}(D^2w^\delta)\preceq (n-j+1)\sigma_{j-1}(D^2w^\delta)I$ for $1\le j\le k$. Applying~\eqref{eq:newton-ibp} to $w^\delta$ and $\eta_j$ gives
\[
 j\int_{B_{r_j}}\sigma_j(D^2w^\delta)\,dx
 \le \int w^\delta\,T_{j-1}(D^2w^\delta):D^2\eta_j\,dx
 \le C(n,j,\eta_j)L\int_{B_{r_{j-1}}}\sigma_{j-1}(D^2w^\delta)\,dx.
\]
Starting at $\sigma_0=1$ on $B_{r_0}$ and iterating $j=1,\dots,k$ bounds $\int_{B_r}\sigma_j(D^2w^\delta)\,dx\le C(n,j,r)L^j$ uniformly in $\delta$. Passing to the weak limit $\delta\downarrow0$ via weak continuity~\cite[Theorem~1.1]{TW99} (shrinking $r$ slightly or applying the bound on $B_{\tilde r}\Supset\overline B_r$) yields the claim.
\end{proof}

\section{Weighted maximal estimate and endpoint integrability}\label{sec:max}

We now prove Theorem~\ref{thm:endpoint} in four steps. After establishing two-sided radial difference inequalities for subharmonic functions in Section~\ref{subsec:max-sphere}, we prove the scale-free telescoping energy estimate for smooth $k$-convex functions on a finite dyadic family of radii in Section~\ref{subsec:max-energy}. Section~\ref{subsec:max-passage} passes first from smooth approximations to rough solutions at fixed $N$ and then lets $N\to\infty$ via a monotone truncation trick to deduce~\eqref{eq:max-estimate}. Finally, Section~\ref{subsec:max-entropy} uses a dyadic reverse distribution inequality to rule out singular mass and deduce~\eqref{eq:l-log2-l}.

\subsection{Spherical averages and a finite family of radii}\label{subsec:max-sphere}

Set $D=B_{7/4}$, $r_0=1/32$, and $r_i=2^{-i}r_0$ for $0\le i\le N$. Fix a smooth, nonnegative, radially nonincreasing kernel $\rho\in C_c^\infty(\overline B_1)$ depending only on $n$, with $\int_{\mathbb R^n}\rho\,dz=1$ and $\rho>0$ on $B_1$. For $u\in C(B_2)\cap\Phi^k(B_2)$, write $\mu=\Delta u$, $\rho_r(z)=r^{-n}\rho(z/r)$, $u_r=u*\rho_r$, $w_r=u_r-u$, and
\[
 q_i=w_{r_i}/r_i^2,\qquad M_N=\max_{0\le i\le N}q_i.
\]
Since $r_0=1/32$, for every $x\in D$ and $0<r\le r_0$ we have $B_r(x)\subset B_{57/32}\Subset B_{15/8}\Subset B_{31/16}$.

\begin{lemma}[Spherical differences and radial gain bounds]\label{lem:sphere}
Let $u\in C(B_2)$ be subharmonic with $\mu=\Delta u\ge0$. For $x\in D$ and $0<s\le r_0$, letting $m_s u(x)$ denote the average of $u$ on $\partial B_s(x)$, one has
\begin{equation}\label{eq:sphere-identity}
 m_s u(x)-u(x)=\frac1{|\mathbb S^{n-1}|}\int_0^s t^{1-n}\mu(B_t(x))\,dt.
\end{equation}
In particular $w_r\ge0$, and there exist positive constants $c,C$ depending only on $n$ and $\rho$ such that for all $x\in D$ and $0<r\le r_0$,
\begin{equation}\label{eq:radial-bounds}
 c r^{2-n}\mu(B_{r/4}(x))\le w_r(x),\qquad u_r(x)-u_{r/2}(x)\le C r^2(\rho_r*\mu)(x).
\end{equation}
\end{lemma}

\begin{proof}
For smooth subharmonic functions, differentiating $m_t u(x)$ in $t$ and applying the divergence theorem gives $\frac{d}{dt}m_t u(x)=\frac1{|\mathbb S^{n-1}|}t^{1-n}\mu(B_t(x))$, so integrating from $\varepsilon\in(0,s)$ to $s$ yields $m_s u(x)-m_\varepsilon u(x)=\frac1{|\mathbb S^{n-1}|}\int_\varepsilon^s t^{1-n}\mu(B_t(x))\,dt$. Applying this to smooth mollifications $u*\phi_\delta$ and letting $\delta\downarrow0$ preserves the identity because $((\Delta u)*\phi_\delta)(B_t(x))\to\mu(B_t(x))$ for every $t$ with $\mu(\partial B_t(x))=0$ (all but countably many $t$), with uniformly bounded integrands on $[\varepsilon,s]$. Letting $\varepsilon\downarrow0$ gives~\eqref{eq:sphere-identity} by continuity of $u$ and monotone convergence.

Integrating~\eqref{eq:sphere-identity} against $|\mathbb S^{n-1}|s^{n-1}\rho_r(s)\,ds$ yields $w_r\ge0$; retaining only $r/2\le s\le 3r/4$ and $r/4\le t\le r/2$ and using $\rho(s/r)\ge\rho(3/4)>0$ gives the first bound in~\eqref{eq:radial-bounds}. For the second bound, translate $x$ to $0$ and rescale to $r=1$. Writing $u_{1/2}(0)=\int_0^1|\mathbb S^{n-1}|s^{n-1}\rho(s)m_{s/2}u(0)\,ds$ gives
\[
 u_1(0)-u_{1/2}(0)=\int_0^1 s^{n-1}\rho(s)\int_{s/2}^s b^{1-n}\mu(B_b(0))\,db\,ds.
\]
By Tonelli's theorem, writing $\mu(B_b(0))=\int_{\{|z|<b\}}d\mu(z)$, a unit mass at $|z|=t\in[0,1)$ contributes only when $b>t$, and hence $s>t$. Enlarging the integration region by dropping $b>t$ and using radial nonincreasing monotonicity of $\rho$ ($\rho(s)\le\rho(t)$ for $s\ge t$), the coefficient of a unit mass at distance $t<1$ is at most
\[
 \int_t^1 \rho(s)s^{n-1}\int_{s/2}^s b^{1-n}\,db\,ds\le C_n\int_t^1 s\rho(s)\,ds\le C_n\rho(t),
\]
including in dimension $n=2$ where the inner integral equals $\log 2$. Rescaling back to radius $r$ gives the second bound in~\eqref{eq:radial-bounds}.
\end{proof}

\subsection{A telescoping energy on a finite family of radii}\label{subsec:max-energy}

We now prove the core deterministic estimate on a finite family of radii for smooth functions.

\begin{lemma}[Telescoping envelope energy]\label{lem:telescoping}
Suppose $u$ is smooth on $B_{15/8}$, $T=\Delta u>0$, and $|Du|\le L_0$ on $B_{15/8}$. Let $Z$ be a smooth positive semidefinite symmetric matrix field on $D=B_{7/4}$ with $\partial_i Z^{ij}=0$ (summing over $i$). Assume $F\ge0$ is measurable and locally integrable on $D$, and
\begin{equation}\label{eq:energy-hyp}
 Z:D^2u\le C_0 F,\qquad Z:D^2u_{r_i}\ge c_0 F\frac{\Delta u_{r_i}}{T} \qquad (0\le i\le N).
\end{equation}
Then for $\chi=\zeta^2$ with $\zeta\in C_c^\infty(D)$, uniformly in $N$,
\begin{equation}\label{eq:telescoping}
 \int_D\chi\,\frac{F}{T}(M_N^2-q_N^2)\,dx
 \le C\int_D |D\zeta|^2\operatorname{tr} Z\,dx+C\int_D \chi F M_N\,dx,
\end{equation}
where $C$ depends only on $n,\rho,L_0,c_0,C_0$.
\end{lemma}

\begin{proof}
Note first that $(\rho_r*\mu)(x)=\Delta(u*\rho_r)(x)=\Delta u_r(x)$, and by~\eqref{eq:radial-bounds} we have $w_r\ge0$. Moreover, for $x\in D$ and $0\le i\le N$, since $x+B_{r_i}\subset B_{15/8}$, the Lipschitz bound $|Du|\le L_0$ gives $0\le w_{r_i}(x)\le L_0 r_i$. For each $P\ge0$ define the nonincreasing, piecewise affine function of $P$
\begin{equation}\label{eq:def-aP}
 a_P(x)=\max\left\{0,\max_{0\le i\le N}\left(\frac{w_{r_i}(x)}{r_i}-P r_i\right)\right\}.
\end{equation}
Clearly $a_P(x)\in[0,L_0]$, and $a_P(x)>0$ precisely when $P<M_N(x)$. Wherever $a_P(x)>0$, let $i(P,x)\in\{0,\dots,N\}$ be the smallest index attaining the maximum and write $r(P,x)=r_{i(P,x)}$; this selection is Borel measurable in $(P,x)$. Away from the finitely many breakpoints in $P$, $r(P,x)$ is unique and $-\partial_P a_P=r(P,x)$.

Whenever $P>q_N(x)$ and $P<M_N(x)$, the $N$th branch value $w_{r_N}/r_N-Pr_N=r_N(q_N-P)$ is strictly negative while $a_P(x)>0$, so the active index must satisfy $i(P,x)<N$. Writing $r=r(P,x)$, comparison with the next smaller radius $r/2=r_{i+1}$ gives $w_r/r-Pr\ge w_{r/2}/(r/2)-P(r/2)$, i.e.\ $w_r-2w_{r/2}\ge Pr^2/2$. Since $w_{r/2}\ge0$, it follows that
\[
 u_r-u_{r/2}=w_r-w_{r/2}\ge w_r-2w_{r/2}\ge\tfrac12 P r^2,
\]
and therefore~\eqref{eq:radial-bounds} yields $\Delta u_r\ge cP$ on $\{q_N<P<M_N\}$. Figure~\ref{fig:gain} illustrates the piecewise affine envelope and the active interval in $P$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[x=1.00cm,y=.92cm]
\node[anchor=west,text=MidnightBlue] at (-.34,4.28)
  {\textbf{A}\quad Normalized envelope $a_P/r_0$};
\fill[mist] (2.5,0) rectangle (5,3.16);
\draw[slate,->] (0,0) -- (5.78,0) node[right] {$P$};
\draw[slate,->] (0,0) -- (0,3.38) node[above] {$a_P/r_0$};
\draw[slate!72,thin] (0,3) -- (3,0);
\draw[slate!72,thin] (0,2) -- (4,0);
\draw[slate!72,thin] (0,1.25) -- (5,0);
\draw[slate!72,dashed,thin] (0,.3125) -- (2.5,0);
\draw[lake,line width=1.6pt,line join=round] (0,3) -- (2,1) -- (3,.5) -- (5,0) -- (5.49,0);
\foreach \x/\y in {2/1,3/.5,5/0}{\fill[lake] (\x,\y) circle (1.9pt);}
\draw[ochre,line width=.8pt] (2.5,0) -- (2.5,2.98);
\draw[ochre,line width=.8pt] (5,0) -- (5,2.98);
\node[below,ochre] at (2.5,0) {$q_N$};
\node[below,ochre] at (5,0) {$M_N$};
\node[below] at (0,0) {$0$};
\node[above right,lake,font=\scriptsize] at (.52,2.48) {$-\partial_P a_P=r_0$};
\draw[slate] (1.72,1.52) -- (2.34,.83);
\node[slate] at (1.58,1.72) {$-\tfrac12 r_0$};
\draw[slate] (4.24,1.02) -- (4.02,.245);
\node[slate] at (4.30,1.28) {$-\tfrac14 r_0$};
\node[MidnightBlue,font=\scriptsize,align=center] at (3.75,2.62) {active branch\\$r\ge 2r_N$};
\end{scope}
\begin{scope}[shift={(6.85,0)},x=1.00cm,y=.92cm]
\node[anchor=west,text=MidnightBlue] at (-.34,4.28)
  {\textbf{B}\quad Integrating the penalty};
\fill[mist] (2.5,0) -- (2.5,1.5) -- (5,3) -- (5,0) -- cycle;
\draw[slate,->] (0,0) -- (5.78,0) node[right] {$P$};
\draw[slate,->] (0,0) -- (0,3.38) node[above] {$y$};
\draw[slate,dashed] (0,0)--(2.5,1.5);
\draw[lake,line width=1.6pt] (2.5,1.5)--(5,3);
\draw[ochre,line width=.8pt] (2.5,0)-- (2.5,1.5);
\draw[ochre,line width=.8pt] (5,0) -- (5,3);
\node[below,ochre] at (2.5,0) {$q_N$};
\node[below,ochre] at (5,0) {$M_N$};
\node[below] at (0,0) {$0$};
\node[lake] at (3.12,2.71) {$y=P$};
\node[MidnightBlue] at (3.75,.84) {$\displaystyle\int_{q_N}^{M_N}P\,dP$};
\end{scope}
\end{tikzpicture}
\caption{Illustration of Lemma~\ref{lem:telescoping} at a single point with $r_i/r_0=2^{-i}$ and $(q_0,q_1,q_2,q_3)=(3,4,5,5/2)$. Panel~A plots $a_P/r_0$: the dashed line is the finest scale $q_3$, which cannot win on the shaded interval $(q_N,M_N)$, forcing $\Delta u_{r(P,x)}\ge cP$ while the slope $-\partial_P a_P=r$ cancels the $r^{-1}$ factor in $(D^2a_P)_{\mathrm{ac}}$. Panel~B shows the resulting integral $\int_{q_N}^{M_N}P\,dP=(M_N^2-q_N^2)/2$.}
\label{fig:gain}
\end{figure}

Now choose $P_*>\sup_{\operatorname{supp}\chi}M_N$, a positive integer $m_*$, and a uniform mesh $P_m=m h$ ($0\le m\le m_*$) with $h=P_*/m_*$. For a fixed step $0\le m<m_*$, write
\[
 a=a_{P_m},\qquad b=a_{P_{m+1}},\qquad \delta=a-b,\qquad g(s)=s+s^2,\qquad H=g(a)-g(b).
\]
Since $0\le b\le a\le L_0$, we have $0\le H\le(1+2L_0)\delta$. All these functions are locally Lipschitz on $D$. In $x$, $a$ is the maximum of finitely many smooth functions on $\overline D$, so adding $\frac12 K|x|^2$ with $K$ sufficiently large makes $a$ convex on $D$. Consequently, the singular part $(D^2a)^s$ of the matrix Radon measure $D^2a$ is positive semidefinite, and by Alexandrov's theorem $a$ has a second-order Taylor expansion at a.e.\ $x\in D$ governed by $(D^2a)_{\mathrm{ac}}(x)$. At any such point with $a(x)>0$, the difference $y\mapsto a(y)-\big(w_r(y)/r-P_m r\big)$ (with $r=r(P_m,x)$ fixed) attains a local minimum zero at $x$, so
\[
 (D^2a)_{\mathrm{ac}}(x)\succeq r^{-1}\big(D^2u_r(x)-D^2u(x)\big).
\]
Because $Z\succeq0$, $\chi H\ge0$, $H=0$ on $\{a=0\}$, and $(D^2a)^s\succeq0$, contracting with $\chi H Z$ preserves the inequality including the singular part:
\begin{equation}\label{eq:step-test}
 \int_{\{a>0\}}\chi\frac Hr Z:D^2u_r\,dx
 \le C_0\int_{\{a>0\}}\chi F\frac Hr\,dx+\int_D\chi H\,Z:d(D^2a),
\end{equation}
where we used $Z:D^2u\le C_0F$ from~\eqref{eq:energy-hyp} and $r=r(P_m,x)$.

To integrate the last term in~\eqref{eq:step-test} by parts, mollify $a$ spatially by $a_\eta=a*\phi_\eta$. Since $\chi H Z$ is continuous and compactly supported in $D$, $D^2a_\eta=(D^2a)*\phi_\eta\rightharpoonup D^2a$ weakly gives $\int_D \chi H Z:D^2a_\eta\,dx\to \int_D \chi H Z:d(D^2a)$. On the other hand, since $\partial_i Z^{ij}=0$ and $Da_\eta\to Da$ in $L^1(\operatorname{supp}\chi)$, writing $|\xi|_Z^2=\xi^T Z\xi$ and $\langle\xi,\eta\rangle_Z=\xi^T Z\eta$, integration by parts on $a_\eta$ and letting $\eta\downarrow0$ gives
\[
 \int_D\chi H\,Z:d(D^2a)=-\int_D\chi\langle Da,DH\rangle_Z\,dx-\int_D H\langle Da,D\chi\rangle_Z\,dx.
\]
Using $g'(s)=1+2s$ and $g'(a)-g'(b)=2\delta$, direct expansion verifies the identity~\eqref{eq:intro-telescope}:
\[
 \langle Da,DH\rangle_Z=\tfrac12\big(g'(a)|Da|_Z^2-g'(b)|Db|_Z^2\big)
 +\tfrac12 g'(b)|Da-Db|_Z^2+\delta|Da|_Z^2.
\]
Since $D\chi=2\zeta D\zeta$ and $H\le(1+2L_0)\delta$, Young's inequality (noting $H=0$ when $\delta=0$ and $\xi^T Z\xi\le|\xi|^2\operatorname{tr} Z$ for $Z\succeq0$) yields
\[
 |H\langle Da,D\chi\rangle_Z|=2H\zeta|\langle Da,D\zeta\rangle_Z|
 \le \chi\delta|Da|_Z^2+(1+2L_0)^2\delta|D\zeta|^2\operatorname{tr} Z.
\]
Substituting these two relations into~\eqref{eq:step-test}, the term $\chi\delta|Da|_Z^2$ cancels and $-\frac12 g'(b)|Da-Db|_Z^2\le0$ is dropped. Summing over $m=0,\dots,m_*-1$, the first pair of gradient energies telescopes to $\frac12\int_D\chi\big(g'(a_{P_{m_*}})|Da_{P_{m_*}}|_Z^2-g'(a_0)|Da_0|_Z^2\big)\,dx\le0$ because $a_{P_{m_*}}\equiv0$ on an open neighborhood of $\operatorname{supp}\chi$, while $\sum_{m=0}^{m_*-1}\delta=a_0\le L_0$ on $\operatorname{supp}\chi$. Thus, writing $r_m(x)=r(P_m,x)$ and $H_m=g(a_{P_m})-g(a_{P_{m+1}})$,
\begin{equation}\label{eq:summed-energy}
 \sum_{m=0}^{m_*-1}\int_{\{a_{P_m}>0\}}\chi\frac{H_m}{r_m}Z:D^2u_{r_m}\,dx
 \le C_0\sum_{m=0}^{m_*-1}\int_{\{a_{P_m}>0\}}\chi F\frac{H_m}{r_m}\,dx
 +C\int_D |D\zeta|^2\operatorname{tr} Z\,dx.
\end{equation}

We now let $h=P_*/m_*\downarrow0$. Whenever $a_{P_m}(x)>0$, testing the branch $r=r_m(x)$ in~\eqref{eq:def-aP} at $P_m+h$ gives $a_{P_{m+1}}(x)\ge a_{P_m}(x)-hr$, so $0\le a_{P_m}(x)-a_{P_{m+1}}(x)\le hr$ and hence $0\le H_m/(hr)\le 1+2L_0$. Define the piecewise constant function on $[0,P_*]\times D$ by
\[
 Q_h(P,x)=\begin{cases}
 \dfrac{H_m(x)}{h\,r_m(x)} &\text{if }P\in[P_m,P_{m+1})\text{ and }a_{P_m}(x)>0,\\[6pt]
 0 &\text{otherwise.}
 \end{cases}
\]
For each fixed $x\in D$, $P\mapsto a_P(x)$ has at most $N+1$ breakpoints; at any $P\in(0,M_N(x))$ outside those breakpoints, for sufficiently small $h$ the interval $[P_m,P_{m+1})$ containing $P$ lies entirely inside a single affine piece, so $a_{P_m}-a_{P_{m+1}}=h r(P,x)$ and $Q_h(P,x)\to g'(a_P(x))\ge1$. Writing the sums in~\eqref{eq:summed-energy} as integrals over $[0,P_*]\times D$ against $dP\,dx$, dominated convergence on the right-hand side ($Q_h\le 1+2L_0$, $Q_h=0$ for $P\ge M_N(x)$ when $h$ is small, and $F\in L^1(\operatorname{supp}\chi)$) bounds the right-hand side in the limit by
\[
 C_0(1+2L_0)\int_D \chi F M_N\,dx+C\int_D |D\zeta|^2\operatorname{tr} Z\,dx.
\]
On the left-hand side, applying Fatou's lemma in $(P,x)$, retaining only $\{q_N(x)<P<M_N(x)\}$, using $g'(a_P)\ge1$, the second inequality in~\eqref{eq:energy-hyp}, and $\Delta u_{r(P,x)}\ge cP$ gives
\[
 \int_D\chi(x)\frac{F(x)}{T(x)}\left(\int_{q_N(x)}^{M_N(x)} c_0 c P\,dP\right)dx
 \le C\int_D |D\zeta|^2\operatorname{tr} Z\,dx+C\int_D\chi F M_N\,dx.
\]
Evaluating the inner integral $\int_{q_N}^{M_N}P\,dP=\frac12(M_N^2-q_N^2)$ proves~\eqref{eq:telescoping}.
\end{proof}

\subsection{Passage to rough Hessian measures}\label{subsec:max-passage}

Next we remove the smoothness assumption on $u$ and pass to the limit $N\to\infty$ to establish~\eqref{eq:max-estimate}.

\begin{proposition}[Weighted maximal estimate]\label{prop:max-estimate}
Under~\eqref{eq:hypotheses}, the weighted maximal inequality~\eqref{eq:max-estimate} holds.
\end{proposition}

\begin{proof}
For $0<\varepsilon<1/64$, set $u^\varepsilon=u*\phi_\varepsilon+\frac{\varepsilon}{2}|x|^2$. Because $15/8+1/64<31/16$, $u^\varepsilon$ is smooth on $B_{15/8}$, and~\eqref{eq:lipschitz} gives $|Du^\varepsilon|\le L_0+2\varepsilon\le L_0+1$ on $B_{15/8}$. Moreover, $u*\phi_\varepsilon\in C^\infty(B_{15/8})\cap\Phi^k(B_{15/8})$ satisfies $D^2(u*\phi_\varepsilon)\in\overline\Gamma_k$, so expanding $\sigma_j(A+\varepsilon I)\ge\binom nj\varepsilon^j>0$ shows that $D^2u^\varepsilon\in\Gamma_k$ and $T^\varepsilon:=\Delta u^\varepsilon\ge n\varepsilon>0$ on $B_{15/8}$. Applying Lemma~\ref{lem:telescoping} to $u^\varepsilon$ with
\[
 Z^\varepsilon=T_{k-1}(D^2u^\varepsilon),\qquad F^\varepsilon=\sigma_k(D^2u^\varepsilon)
\]
is legitimate: $Z^\varepsilon\succeq0$ is divergence-free by Lemma~\ref{lem:newton}(ii); $Z^\varepsilon:D^2u^\varepsilon=kF^\varepsilon$ by Euler's identity ($C_0=k$); and since radial convolution preserves $\overline\Gamma_k$, Lemma~\ref{lem:newton}(i) gives $Z^\varepsilon:D^2u_{r_i}^\varepsilon\ge F^\varepsilon\,\Delta u_{r_i}^\varepsilon/T^\varepsilon$ ($c_0=1$). Choosing a smooth cutoff $0\le\chi=\zeta^2\le1$ supported in $D=B_{7/4}$ with $\chi=1$ on $B_{5/4}$, we obtain
\begin{equation}\label{eq:eps-telescoping}
 \int_D\chi\,\frac{F^\varepsilon}{T^\varepsilon}\big((M_N^\varepsilon)^2-(q_N^\varepsilon)^2\big)\,dx
 \le C\int_D |D\zeta|^2\operatorname{tr} Z^\varepsilon\,dx+C\int_D \chi F^\varepsilon M_N^\varepsilon\,dx.
\end{equation}
Here $\operatorname{tr} Z^\varepsilon=(n-k+1)\sigma_{k-1}(D^2u^\varepsilon)$, whose integral on $\operatorname{supp}\zeta\Subset B_{7/4}$ is bounded uniformly in $\varepsilon$ by Lemma~\ref{lem:newton}(iii) (applied to $u^\varepsilon$ with uniform $L^\infty$ bound $L+2$).

Keep $N\ge1$ fixed and let $\varepsilon\downarrow0$. Since $u^\varepsilon\to u$ uniformly on $\overline D$, for fixed $N$ the functions $q_i^\varepsilon$ and $M_N^\varepsilon$ converge uniformly on $\overline D$ to $q_i$ and $M_N$, while weak continuity~\cite[Theorem~1.1]{TW99} gives $F^\varepsilon\,dx=\mu_k[u^\varepsilon]\rightharpoonup \mu_k[u]=f\,dx$ weakly on $D$. Consequently,
\[
 \int_D\chi F^\varepsilon M_N^\varepsilon\,dx\longrightarrow\int_D\chi f M_N\,dx\le\Lambda\int_D\chi M_N\,dx.
\]
On the left-hand side of~\eqref{eq:eps-telescoping}, write $D^2u=(D^2u)_{\mathrm{ac}}\,dx+(D^2u)^s$. At Lebesgue-a.e.\ $x\in D$, Lebesgue differentiation gives $((D^2u)_{\mathrm{ac}}*\phi_\varepsilon)(x)\to(D^2u)_{\mathrm{ac}}(x)$, while vanishing symmetric density of the singular part gives $|((D^2u)^s*\phi_\varepsilon)(x)|\le C\varepsilon^{-n}|(D^2u)^s|(B_\varepsilon(x))\to0$. Hence $D^2u^\varepsilon(x)\to A(x)=(D^2u)_{\mathrm{ac}}(x)$ Lebesgue-a.e.\ on $D$. By Lemma~\ref{lem:matrix-density}, $T^\varepsilon(x)\to T(x)>0$ and $F^\varepsilon(x)\to\sigma_k(A(x))=f(x)\ge\lambda$ a.e.\ on $D$. Since the integrand on the left of~\eqref{eq:eps-telescoping} is nonnegative, Fatou's lemma yields
\[
 I_N:=\int_D\chi\,\frac{M_N^2-q_N^2}{T}\,dx\le C+C\int_D\chi M_N\,dx.
\]

By~\eqref{eq:sphere-identity} and Tonelli's theorem, for $r=r_N\le1/32$ (so $B_t(x)\subset B_{15/8}$ for $x\in D$ and $t\le r$),
\[
 \int_D q_N\,dx\le C r^{-2}\int_0^r\int_D t^{1-n}\mu(B_t(x))\,dx\,dt
 \le C r^{-2}\mu(B_{15/8})\int_0^r t\,dt\le C\mu(B_{15/8})\le C.
\]
Since $(M_N-q_N)^2\le M_N^2-q_N^2$ and $\int_D\chi T\,dx\le\mu(D)\le C$, Cauchy--Schwarz gives
\[
 \int_D\chi M_N\,dx\le\int_D q_N\,dx+\int_D\chi(M_N-q_N)\,dx
 \le C+I_N^{1/2}\left(\int_D\chi T\,dx\right)^{1/2}\le C+C I_N^{1/2}.
\]
Because $M_N\le L_0/r_N$ is bounded and $T\ge c_\lambda>0$ a.e.\ for fixed $N$, we have $I_N<\infty$, so $I_N\le C+C I_N^{1/2}$ implies $I_N\le C$ uniformly in $N$.

To pass to $N\to\infty$ without presuming uniform $L^1$ integrability of $q_N^2/T$, fix an arbitrary integer $K\ge1$. For every $N\ge K$, we have $M_N\ge M_K$ and $M_N\ge q_N\ge0$, whence
\[
 M_N^2-q_N^2\ge (M_K^2-q_N^2)_+\ge0.
\]
At Lebesgue-a.e.\ $x\in D$, $\mu$ has Lebesgue differentiation limit $\mu(B_s(x))/|B_s|\to T(x)$ as $s\downarrow0$. Rescaling $s=r\sigma$, $t=r\tau$ in~\eqref{eq:sphere-identity} and integrating against $|\mathbb S^{n-1}|s^{n-1}\rho_r(s)\,ds$ gives
\[
 q_N(x)\longrightarrow c_\rho T(x),\qquad
 c_\rho=|B_1|\int_0^1\frac{\sigma^{n+1}\rho(\sigma)}{2}\,d\sigma
 =\frac1{2n}\int_{\mathbb R^n}|z|^2\rho(z)\,dz>0.
\]
Keeping $K$ fixed and letting $N\to\infty$, Fatou's lemma applied to the nonnegative integrands $\chi(M_K^2-q_N^2)_+/T$ gives
\[
 \int_D\chi\frac{(M_K^2-c_\rho^2 T^2)_+}{T}\,dx\le\liminf_{N\to\infty}I_N\le C.
\]
Since $M_K^2\le(M_K^2-c_\rho^2 T^2)_++c_\rho^2 T^2$ and $\chi=1$ on $B_{5/4}$, we obtain
\[
 \int_{B_{5/4}}\frac{M_K^2}{T}\,dx\le C+c_\rho^2\int_{B_{5/4}}T\,dx\le C
\]
uniformly in $K$. Letting $K\to\infty$ by monotone convergence gives $\int_{B_{5/4}}(\sup_{i\ge0}q_i)^2/T\,dx\le C$. For any $0<s\le r_*=r_0/8$, we have $4s\le r_0/2$, so there exists $i\ge1$ with $4s\le r_i<8s$; then $B_s(x)\subset B_{r_i/4}(x)$ and the first inequality in~\eqref{eq:radial-bounds} yields $\mu(B_s(x))/|B_s|\le C q_i(x)$. Taking the supremum over $0<s\le r_*$ proves~\eqref{eq:max-estimate}.
\end{proof}

\subsection{Dyadic reverse distribution and two logarithms}\label{subsec:max-entropy}

We now show that any measure satisfying~\eqref{eq:max-estimate} has no singular part and belongs to $L\log^2 L$.

\begin{lemma}[From maximal weight to $L\log^2 L$]\label{lem:entropy}
Suppose $\mu$ is a positive Radon measure of bounded mass in $B_{3/2}$, $T=d\mu_{\mathrm{ac}}/dx$, and~\eqref{eq:max-estimate} holds, with the conventions $0/0=0$ and $b/0=+\infty$ for $b>0$. Then $\mu$ is absolutely continuous on $B_1$ and $\int_{B_1}T\log^2(2+T)\,dx\le C$, quantitatively in the bound~\eqref{eq:max-estimate}, $\mu(B_{3/2})$, and $n$.
\end{lemma}

\begin{proof}
We localize inside $B_{5/4}$ so that no maximal integrability near $\partial B_{5/4}$ is needed. Choose $\ell=2^{-m}$ with $\sqrt n\,\ell<r_*/2$, and cover $B_1$ by the finitely many half-open grid cubes $Q$ of side length $\ell$ intersecting $B_1$. Since $\operatorname{diam} Q<r_*/2<1/4$, every such $Q$ lies in $B_{5/4}$. Fix one such cube $Q$, and let $M$ be the dyadic maximal density of $\mu$ over all dyadic subcubes $Q'\subset Q$ (including $Q$ itself). For any $x\in Q'\subset Q$, setting $s=2\operatorname{diam}(Q')<r_*$ gives $Q'\subset B_s(x)$ and $|B_s|=|B_1|(2\sqrt n)^n|Q'|$, whence $M\le C_n\mathcal M\mu$ on $Q$.

In particular $\int_Q M^2/T\,dx\le C_n C<\infty$. By our convention $b/0=+\infty$, this forces $M=0$ a.e.\ on $\{x\in Q:T(x)=0\}$. Thus Cauchy--Schwarz on $Q\cap\{T>0\}$ yields
\[
 \int_Q M\,dx=\int_{Q\cap\{T>0\}}\frac{M}{T^{1/2}}\,T^{1/2}\,dx
 \le\left(\int_Q\frac{M^2}{T}\,dx\right)^{1/2}\left(\int_Q T\,dx\right)^{1/2}<\infty.
\]

Let $\mu=\mu_{\mathrm{ac}}+\mu^s$ with $\mu^s$ carried by a Lebesgue-null Borel set $E_s\subset Q$, and set $S=+\infty$ on $E_s$ and $S=T$ on $Q\setminus E_s$. Consider $\tau=dx+\mu$ on $Q$, with Radon--Nikodym densities $f_1=d(dx)/d\tau$ and $f_2=d\mu/d\tau=1-f_1$. By martingale convergence on nested dyadic subcubes $Q_j(x)$ of $Q$, $\mu(Q_j(x))/\tau(Q_j(x))\to f_2(x)$ and $|Q_j(x)|/\tau(Q_j(x))\to f_1(x)$ $\tau$-a.e. On $Q\setminus E_s$, $f_1>0$ and $f_2/f_1=T$ $dx$-a.e.\ (hence $\mu$-a.e.\ on $Q\setminus E_s$); on $E_s$, $dx(E_s)=0$ implies $f_1=0$ and $f_2=1$ $\mu^s$-a.e. Thus $\mu(Q_j(x))/|Q_j(x)|\to S(x)$ $\mu$-a.e.\ on $Q$. For any $t>\mu(Q)/|Q|$, $\mu$-a.e.\ point of $\{x\in Q:S>t\}$ therefore lies in a maximal dyadic subcube $Q'\subsetneq Q$ with $\mu(Q')/|Q'|>t$, whose parent $Q''\subset Q$ satisfies $\mu(Q'')/|Q''|\le t$. These maximal subcubes are pairwise disjoint and contained in $\{x\in Q:M>t\}$, while $\mu(Q')\le\mu(Q'')\le t|Q''|=2^n t|Q'|$. Summing over $Q'$ yields the reverse distribution inequality
\begin{equation}\label{eq:reverse-dist}
 \mu\{x\in Q:S>t\}\le 2^n t\,|\{x\in Q:M>t\}| \qquad \big(t>\mu(Q)/|Q|\big).
\end{equation}
Since $S=+\infty$ on $E_s$ and $M\in L^1(Q)$, letting $t\to\infty$ gives
\[
 \mu^s(Q)\le 2^n t\,|\{x\in Q:M>t\}|\le 2^n\int_{\{x\in Q:M>t\}}M\,dx\longrightarrow0,
\]
so $\mu^s(Q)=0$ and $\mu=T\,dx$ on $Q$.

To obtain both logarithms, fix $t_0=\max(1,\mu(Q)/|Q|)\le C$, let $A>t_0$, and set $L_A(w)=\log(2+\min(w,A))$. Integrating~\eqref{eq:reverse-dist} against $\frac{2\log(2+t)}{2+t}$ over $(t_0,A)$ and applying Tonelli's theorem on the left gives
\[
 \int_{t_0}^A\frac{2\log(2+t)}{2+t}\mu\{x\in Q:T>t\}\,dt
 =\int_{\{x\in Q:T>t_0\}}T(x)\big[L_A(T(x))^2-\log^2(2+t_0)\big]\,dx.
\]
On the right-hand side, since $\frac{2t}{2+t}\le2$ and $t\mapsto\log(2+t)$ is increasing,
\begin{align*}
 \int_{t_0}^A\frac{2\log(2+t)}{2+t}2^n t\,|\{x\in Q:M>t\}|\,dt
 &\le 2^{n+1}\int_Q\left(\int_0^{\min(M(x),A)}\log(2+t)\,dt\right)dx\\
 &\le 2^{n+1}\int_Q M L_A(M)\,dx.
\end{align*}
Setting $X_A=\int_Q T L_A(T)^2\,dx$, noting $X_A\le\log^2(2+A)\int_Q T\,dx<\infty$, and applying Cauchy--Schwarz on $Q\cap\{T>0\}$ gives
\[
 X_A\le C+C\int_Q M L_A(M)\,dx
 \le C+C\left(\int_Q\frac{M^2}{T}\,dx\right)^{1/2}\left(\int_Q T L_A(M)^2\,dx\right)^{1/2}.
\]
At Lebesgue-a.e.\ $x\in Q$, dyadic differentiation gives $T(x)\le M(x)$. For $0<T\le M$, checking the three ranges $M\le A$, $T\le A<M$, and $A<T$ verifies $L_A(M)\le L_A(T)+\log(M/T)$ in every case, while $\log(M/T)\le M/T$ gives $T\log^2(M/T)\le M^2/T$. Hence
\[
 \int_Q T L_A(M)^2\,dx\le 2X_A+2\int_Q\frac{M^2}{T}\,dx\le 2X_A+C.
\]
Thus $X_A\le C+C(2X_A+C)^{1/2}$, yielding $X_A\le C$ independently of $A$. Letting $A\to\infty$ by monotone convergence and summing over the finite cover of $B_1$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
Proposition~\ref{prop:max-estimate} proves~\eqref{eq:max-estimate}. Lemma~\ref{lem:entropy} then shows that $\mu=\Delta u$ is absolutely continuous on $B_1$ with $\int_{B_1}T\log^2(2+T)\,dx\le C$. By~\eqref{eq:matrix-decomp}, $D^2u=S_u\Delta u=(S_uT)\,dx$ has no singular part on $B_1$ and satisfies $|D^2u|\le T$ a.e., establishing~\eqref{eq:l-log2-l}. Finally, for any $B_{2r}(x_0)\Subset B_2$, the rescaled function $\tilde u(y)=r^{-2}u(x_0+ry)$ satisfies~\eqref{eq:hypotheses} on $B_2$ with density $f(x_0+r\,\cdot)$ (and $L$ replaced by $r^{-2}L$), so $D^2u$ has no singular part on $B_r(x_0)$; covering compact subsets proves local absolute continuity throughout $B_2$.
\end{proof}

\section{Sharpness of the square logarithm}\label{sec:sharpness}

We now construct the examples establishing Theorem~\ref{thm:sharpness}. Our starting point is Mooney's construction of singular lines for $\det D^2U=1$ in dimension three~\cite[Sections~5--6]{Moo15b}. To reach the exact logarithmic order two, we modify the construction in three respects: a separated three-dimensional barrier retains a full linear corner in $y$; the boundary datum in $x$ has curvature prescribed directly by distance to a thin Cantor set $S$; and the tube size of $S$ and the barrier curvature profile are coupled on sparse scales tailored to the prescribed multiplier $\ell$.

\subsection{Thin Cantor sets and curvature-budget profiles}\label{subsec:sharp-cantor}

Fix $0<a<1/6$. Suppose $\delta:[0,\infty)\to(0,\infty)$ is nonincreasing and integrable on $[0,\infty)$ and satisfies the shift control
\begin{equation}\label{eq:delta-shift}
 \delta(T+b)\ge e^{-ab}\delta(T)\qquad(T,b\ge0).
\end{equation}
In particular $\delta(T)\to0$ as $T\to\infty$ and $\log\delta$ is $a$-Lipschitz. Define the curvature profile
\begin{equation}\label{eq:D-def}
 D(T)=\delta(3T)^{-2},\qquad D(T)\le D(T+b)\le e^{6ab}D(T)\qquad(T,b\ge0).
\end{equation}
Suppose $M:[0,\infty)\to(0,1]$ is nonincreasing with $M(0)=1$, $M(T)\to0$ as $T\to\infty$, and
\begin{equation}\label{eq:M-budget}
 M(T+b)\ge e^{-b}M(T)\qquad(T,b\ge0),\qquad \int_0^\infty M(T)\,dD(T)<\infty,
\end{equation}
where $dD$ is the Lebesgue--Stieltjes measure of the continuous nondecreasing function $D$.

\begin{lemma}[Cantor indexing set and boundary profile]\label{lem:cantor}
Fix $0<\rho<1/4$ and set $h=\rho/8$. Given $\delta$ and $M$ satisfying~\eqref{eq:delta-shift}--\eqref{eq:M-budget}, there exist a compact set $S\subset[-h/2,h/2]$ of Lebesgue measure zero, a probability measure $\omega$ supported on $S$, and a convex function $v\in C^1([-\rho,\rho])$ satisfying the following properties:
\begin{enumerate}
\item[(i)] For all $0<r<h$, the one-dimensional $r$-neighborhood $S_r=\{x:\operatorname{dist}(x,S)<r\}$ obeys
\begin{equation}\label{eq:cantor-tube}
 \frac h4 M(L_r)\le |S_r|\le 6 M(L_r),
\end{equation}
and the Frostman bound holds:
\begin{equation}\label{eq:frostman}
 \omega([x-r,x+r])\le C(\rho)\frac{r}{M(L_r)}\qquad(x\in\mathbb R,\ 0<r<h).
\end{equation}
\item[(ii)] With $v(0)=v'(0)=0$ and $v''(x)=D(\log(1/\operatorname{dist}(x,S)))$ a.e.\ on $[-\rho,\rho]$ (having no singular second derivative), setting $F(z)=\int_0^{|z|}(|z|-r)D(L_r)\,dr$ for $|z|\le 2\rho$, one has the uniform separation
\begin{equation}\label{eq:v-sep}
 v(x)-v(s)-v'(s)(x-s)\ge F(x-s)\qquad(s\in S,\ |x|\le\rho).
\end{equation}
Moreover, $\int_{-\rho}^\rho v''(x)\,dx\le 2\rho D(0)+16\int_0^\infty M(T)\,dD(T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Construct $S$ inside the closed interval $I_0=[-h/2,h/2]$. For each integer $N\ge0$, set
\[
 d_N=\left\lfloor\log_2\frac1{M(N\log 2)}\right\rfloor.
\]
Since $M(0)=1$, $d_0=0$; by monotonicity and $M(N\log 2)\ge \frac12 M((N-1)\log 2)$, we have $d_N-d_{N-1}\in\{0,1\}$. Beginning with $I_0$, at step $N\ge1$ replace each surviving closed interval of generation $N-1$ by both of its closed dyadic halves if $d_N-d_{N-1}=0$, and by its left closed dyadic half alone if $d_N-d_{N-1}=1$. Let $U_N$ be the union of the $2^{N-d_N}$ surviving closed intervals of length $h2^{-N}$, and put $S=\bigcap_{N\ge0} U_N$. Because the left half is retained at every step, the left endpoint of each interval in $U_N$ remains in $S$. Hence the open interior of $U_N$ lies in $S_{h2^{-N}}$, while $S_{h2^{-N}}$ is contained in the union of the open threefold dilates of the intervals in $U_N$; thus $h2^{-d_N}\le|S_{h2^{-N}}|\le 3h2^{-d_N}$. Using $\frac12 M(N\log 2)<2^{-d_N}\le M(N\log 2)$, $L_{h2^{-N}}=N\log 2+\log(1/h)>N\log 2$, and~\eqref{eq:M-budget}, we obtain
\[
 \frac h2 M(L_{h2^{-N}})\le h 2^{-d_N}\le 3 M(L_{h2^{-N}}).
\]
For arbitrary $0<r<h$, choosing $N\ge1$ with $h2^{-N}\le r<h2^{-(N-1)}$ and applying~\eqref{eq:M-budget} across shifts of $\log 2$ gives~\eqref{eq:cantor-tube}. In particular $|S|\le\lim_{r\downarrow0}|S_r|=0$. Defining $\omega$ by splitting mass equally at every two-child step (or equivalently on the space of binary sequences before mapping to $I_0$), each interval in $U_N$ carries mass $2^{-N+d_N}$. For $0<r<h$, picking $N\ge0$ with $h2^{-(N+1)}\le r<h2^{-N}$, any interval $[x-r,x+r]$ meets at most three intervals of $U_N$, so $\omega([x-r,x+r])\le 3\cdot 2^{-N+d_N}\le C(\rho)r/M(L_r)$, proving~\eqref{eq:frostman}.

For~(ii), since $\rho<1/4$ and $S\subset[-h/2,h/2]$, $\operatorname{dist}(x,S)\le 2\rho<1/2$ for all $x\in[-\rho,\rho]$, so $\log(1/\operatorname{dist}(x,S))>0$. Writing $D(T)=D(0)+\int_{(0,T]}dD(t)$ and applying Tonelli's theorem together with~\eqref{eq:cantor-tube} (for $e^{-t}<h$, $|S_{e^{-t}}|\le 6M(t)$; for $e^{-t}\ge h$, $|S_{e^{-t}}\cap(-\rho,\rho)|\le 2\rho\le (2\rho/h)e^{-t}\le 16 M(t)$ by~\eqref{eq:M-budget}), we get
\[
 \int_{-\rho}^\rho v''(x)\,dx\le 2\rho D(0)+\int_0^\infty |S_{e^{-t}}\cap(-\rho,\rho)|\,dD(t)
 \le 2\rho D(0)+16\int_0^\infty M(t)\,dD(t)<\infty.
\]
Hence $v\in C^1([-\rho,\rho])$ is convex with $v''\in L^1([-\rho,\rho])$. Finally, for any $s\in S$ and $|x|\le\rho$, using $\operatorname{dist}(\xi,S)\le|\xi-s|$ in $v(x)-v(s)-v'(s)(x-s)=\int_s^x (x-\xi)v''(\xi)\,d\xi$ gives~\eqref{eq:v-sep}.
\end{proof}

\subsection{A three-dimensional barrier with a linear corner}\label{subsec:sharp-barrier}

For $|y|\le 2\rho<1/2$ set
\[
 G(y)=|y|+\int_0^{|y|}(|y|-r)\frac{\delta(L_r)}{r}\,dr,\qquad
 H(y)=\int_0^{|y|}\delta(L_r)\,dr.
\]
Substituting $r=e^{-T}$ gives $\int_0^{|y|}(\delta(L_r)/r)\,dr=\int_{L_{|y|}}^\infty\delta(T)\,dT\le\int_0^\infty\delta(T)\,dT$, so
\begin{equation}\label{eq:GH-linear}
 |y|\le G(y)\le\left(1+\int_0^\infty\delta(T)\,dT\right)|y|,\qquad 0\le H(y)\le\delta(0)|y|.
\end{equation}

\begin{lemma}[Corner barrier]\label{lem:barrier}
Define on $Q_{2\rho}=(-2\rho,2\rho)^3\subset\mathbb R^3$
\begin{equation}\label{eq:barrier-def}
 w(x,y,t)=(1+t^2)F(x)+G(y)+t^2H(y).
\end{equation}
If $\rho>0$ is sufficiently small depending only on $a$, then $w$ is convex on $Q_{2\rho}$ and its Alexandrov measure satisfies $\mu_3[w]\ge c\,dx\,dy\,dt$ on $Q_{2\rho}$, where $c=c(a,\delta(0))>0$.
\end{lemma}

\begin{proof}
For $z\in(0,2\rho)$, monotonicity of $D$ and~\eqref{eq:D-def} yield $F''(z)=D(L_z)$,
\begin{align*}
 F(z)&\ge D(L_z)\int_0^z(z-r)\,dr=\tfrac12 z^2D(L_z),\\
 F'(z)&=\int_0^z D(L_r)\,dr\le D(L_z)z^{6a}\int_0^z r^{-6a}\,dr=\frac{z D(L_z)}{1-6a},
\end{align*}
since $6a<1$. Similarly, $H'(z)=\delta(L_z)$ is nondecreasing and locally Lipschitz (so $H''(z)\ge0$ a.e.), $G''(z)=\delta(L_z)/z>0$, and~\eqref{eq:delta-shift} gives
\[
 H(z)=\int_0^z\delta(L_r)\,dr\ge\delta(L_z)z^{-a}\int_0^z r^a\,dr=\frac{z\delta(L_z)}{1+a}.
\]
Consequently, off the planes $\{x=0\}$ and $\{y=0\}$,
\[
 \frac{(F')^2}{F''}\le C_a F,\qquad C_a=\frac{2}{(1-6a)^2},\qquad
 \frac{(H')^2}{G''}=z\delta(L_z)\le (1+a)H.
\]

At almost every $(x,y,t)\in Q_{2\rho}$ with $xy\ne0$, the top-left $2\times2$ block of $D^2w$ is diagonal with positive entries $(1+t^2)F''(x)\ge F''(|x|)$ and $G''(y)+t^2H''(y)\ge G''(|y|)$. Its Schur complement is bounded below by
\[
 2(F+H)-4t^2\left(\frac{(F')^2}{(1+t^2)F''}+\frac{(H')^2}{G''+t^2H''}\right)
 \ge 2(F+H)-4t^2\big(C_a F+(1+a)H\big)\ge F+H
\]
provided $16\rho^2\max(C_a,1+a)\le1$. Furthermore, the singular part of $D^2w$ comes solely from the summand $|y|$: indeed $D(L_z)\le D(0)z^{-6a}$ with $6a<1$ implies $\lim_{x\to0}F'(x)=0$ with $F''\in L^1$; $\delta(T)\to0$ implies $\lim_{y\to0}H'(y)=0$ with $H''\in L^1$; and $\delta\in L^1(0,\infty)$ implies $\lim_{y\to0}(G-|y|)'(y)=\lim_{y\to0}\int_{L_{|y|}}^\infty\delta=0$ with $(G-|y|)''\in L^1$. Thus $w-|y|\in W^{2,1}_{\mathrm{loc}}(Q_{2\rho})$ and $D^2w\succeq0$ distributionally, proving convexity of $w$.

For $xy\ne0$ almost everywhere, multiplying the diagonal entries by the Schur complement gives
\[
 \det D^2w\ge D(L_{|x|})\,\frac{\delta(L_{|y|})}{|y|}(F(x)+H(y)).
\]
If $|y|\ge|x|^3$, then $L_{|y|}\le 3L_{|x|}$, so monotonicity of $\delta$ gives $\delta(L_{|y|})\ge\delta(3L_{|x|})=D(L_{|x|})^{-1/2}$, and the $H$ term yields
\[
 \det D^2w\ge (1+a)^{-1}D(L_{|x|})\delta(L_{|y|})^2\ge (1+a)^{-1}.
\]
If $|y|<|x|^3$, using $\delta(L_{|y|})\ge\delta(0)|y|^a$ and $D(L_{|x|})\ge D(0)$ in the $F$ term gives
\[
 \det D^2w\ge \tfrac12 D(0)^2\delta(0)|x|^2|y|^{a-1}
 \ge \tfrac12\delta(0)^{-3}|x|^{3a-1}
 \ge \tfrac12\delta(0)^{-3},
\]
since $3a-1<0$ and $|x|<2\rho<1$. Figure~\ref{fig:barrier} depicts the singular segments and this two-regime balance. By Lemma~\ref{lem:matrix-density} with $j=k=n=3$, the absolutely continuous density of $\mu_3[w]$ equals $\det D^2w$ a.e., and its singular part is nonnegative, completing the proof.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.94cm,font=\small]
\begin{scope}[x=.94cm,y=.94cm]
\node[anchor=west,text=MidnightBlue] at (-.35,4.52)
  {\textbf{A}\quad Parallel singular segments};
\draw[slate!60,dashed] (.65,1.25) -- (4.85,1.25);
\draw[slate,->] (2.75,1.25) -- (5.35,1.25) node[right] {$x$};
\draw[slate,->] (2.75,1.25) -- (1.85,.45) node[below left] {$y$};
\draw[slate,->] (2.75,1.25) -- (2.75,3.38) node[above] {$t$};
\foreach \x in {1.15,1.48,2.05,2.38,3.25,3.58,4.15,4.48}{
  \draw[lake,line width=1.45pt] (\x,.45) -- (\x,2.75);
  \fill[lake] (\x,1.25) circle (1.5pt);
}
\fill[amber,opacity=.52] (3.25,.45) -- (3.72,.82) -- (3.72,3.12) -- (3.25,2.75) -- cycle;
\fill[amber,opacity=.52] (3.25,.45) -- (2.78,.10) -- (2.78,2.40) -- (3.25,2.75) -- cycle;
\draw[ochre,thick] (3.25,.45) -- (3.25,2.75);
\node[lake,font=\scriptsize,align=center] at (1.02,3.34)
  {singular segments\\[-1pt]($s\in S$)};
\draw[->,lake,thin] (1.25,3.02) -- (1.45,2.42);
\node[ochre,font=\scriptsize,align=left] at (4.54,3.38)
  {barrier $W_s$ forces\\[-1pt]$U\ge A|y|$ on $y=0$};
\draw[->,ochre,thin] (4.05,3.06) -- (3.44,2.56);
\end{scope}
\begin{scope}[shift={(6.85,0)},x=.94cm,y=.94cm]
\node[anchor=west,text=MidnightBlue] at (-.20,4.52)
  {\textbf{B}\quad Determinant regimes of $w$};
\begin{scope}
\clip (.55,.25) rectangle (5.15,3.48);
\fill[amber,opacity=.62]
  plot[domain=-2.30:2.30,samples=55] ({2.85+\x},{1.85+0.09*abs(\x)*abs(\x)*abs(\x)}) --
  plot[domain=2.30:-2.30,samples=55] ({2.85+\x},{1.85-0.09*abs(\x)*abs(\x)*abs(\x)}) -- cycle;
\fill[mist,opacity=.58]
  (.55,3.55) -- (5.15,3.55) --
  plot[domain=2.30:-2.30,samples=55] ({2.85+\x},{1.85+0.09*abs(\x)*abs(\x)*abs(\x)}) -- cycle;
\fill[mist,opacity=.58]
  (.55,.25) -- (5.15,.25) --
  plot[domain=2.30:-2.30,samples=55] ({2.85+\x},{1.85-0.09*abs(\x)*abs(\x)*abs(\x)}) -- cycle;
\draw[lake,thick,domain=-2.30:2.30,samples=60] plot ({2.85+\x},{1.85+0.09*abs(\x)*abs(\x)*abs(\x)});
\draw[lake,thick,domain=-2.30:2.30,samples=60] plot ({2.85+\x},{1.85-0.09*abs(\x)*abs(\x)*abs(\x)});
\end{scope}
\draw[slate,->] (.40,1.85) -- (5.40,1.85) node[right] {$x$};
\draw[slate,->] (2.85,.15) -- (2.85,3.70) node[above] {$y$};
\node[MidnightBlue,font=\scriptsize,align=center] at (1.66,3.20)
  {$|y|\ge |x|^3$:\\[1pt]$H$-term $\gtrsim D(L_{|x|})\delta(L_{|y|})^2\ge 1$};
\node[ochre,font=\scriptsize,align=center] at (4.10,-.16)
  {$|y|<|x|^3$:\ $F$-term $\gtrsim |x|^2|y|^{a-1}\ge |x|^{3a-1}$};
\draw[->,ochre,thin] (4.32,.08) -- (4.35,1.56);
\node[lake,font=\scriptsize,above right] at (4.70,2.84) {$|y|=|x|^3$};
\end{scope}
\end{tikzpicture}
\caption{Geometric structure of the sharpness barrier (Lemmas~\ref{lem:cantor}--\ref{lem:barrier}). Panel~A shows the parallel singular segments $\{s\}\times\{0\}\times[-\rho/8,\rho/8]$ in $(x,y,t)$ along which the barrier $W_s$ enforces a linear corner $A|y|$. Panel~B illustrates the two regimes maintaining $\det D^2w\ge c$ in the $(x,y)$-plane: the $H$-term dominates in $|y|\ge |x|^3$ via $D(T)=\delta(3T)^{-2}$, while the $F$-term compensates for the thinness of $y$ in $|y|<|x|^3$ because $6a<1$.}
\label{fig:barrier}
\end{figure}

\subsection{Parallel singular segments and curvature tails}\label{subsec:sharp-tails}

To bridge the three-dimensional barrier to $n$ dimensions and extract curvature tails and Hausdorff gauges, we solve an Alexandrov Dirichlet problem on $B_\rho\subset\mathbb R^3$. We first recall the standard Alexandrov comparison principle on a ball, including its short proof for completeness.

\begin{proposition}[Curvature tail and tube lower bounds]\label{prop:tail-lower}
Let $3\le k\le n$ and let $\delta,M$ satisfy~\eqref{eq:delta-shift}--\eqref{eq:M-budget}, with $\rho>0$ chosen as in Lemma~\ref{lem:barrier}. Then there exist a bounded convex solution $u$ of $\mu_k[u]=dX$ on $B_2^n$ with $D^2u\in L^1_{\mathrm{loc}}(B_2^n)$, a compact set $E\subset B_{1/2}^n\cap\Sigma$ where $u$ is nondifferentiable, and positive constants $c_1,c_2,c_3,r_1$ depending only on $n,k,a,\delta(0),\int_0^\infty\delta,\int_0^\infty M\,dD$, and $\rho$ such that for all $0<r<r_1$, writing $f=|D^2u|_{\mathrm{op}}$ (and hence also for $|D^2u|$ in Frobenius norm),
\begin{equation}\label{eq:tail-lower}
 \int_{B_1^n\cap\{f>c_1/r\}}u_{22}\,dX\ge c_2 M(L_r),
 \qquad |E_r|\ge c_3 r M(L_r),
\end{equation}
and moreover $\mathcal H^g(E)>0$ for the gauge $g(r)=r^{n-1}/M(L_r)$.
\end{proposition}

\begin{proof}
Let $v$ and $S\subset[-h/2,h/2]$ be given by Lemma~\ref{lem:cantor}. On the three-dimensional ball $B_\rho\subset\mathbb R^3$, let $U\in C(\overline B_\rho)$ be the unique convex Alexandrov solution of
\begin{equation}\label{eq:3d-MA}
 \det D^2U=1 \quad\text{in }B_\rho,\qquad U|_{\partial B_\rho}=C_0(v(x)+|y|),
\end{equation}
which exists by~\cite[Lemma~5.1]{Moo15b} (or by smooth boundary approximation using~\cite[Theorem~1.1]{Tru95}, uniform interior bounds, and weak continuity). Recall the Alexandrov comparison principle: if $V,W\in C(\overline B_\rho)$ are convex with $V\le W$ on $\partial B_\rho$ and $\mu_3[V]\ge\mu_3[W]$ in $B_\rho$, then $V\le W$ in $B_\rho$. Indeed, setting $V_\varepsilon(X)=V(X)+\varepsilon(|X|^2-\rho^2)$, if $E=\{V_\varepsilon>W\}$ were nonempty, subtracting any supporting plane of $V_\varepsilon$ at a point of $E$ from $W$ would give a negative minimum in $E$ and nonnegative values off $E$, forcing $\partial V_\varepsilon(E)\subset\partial W(E)$; the subgradient volume formula $\mu_3[V](E)=|\partial V(E)|$ would then give $\mu_3[V_\varepsilon](E)\le\mu_3[W](E)$, contradicting $\mu_3[V_\varepsilon]\ge\mu_3[V]+(2\varepsilon)^3\,dX$ (obtained by expanding smooth convex approximants and passing to the weak limit). Letting $\varepsilon\downarrow0$ gives $V\le W$.

Choose $A>0$ such that $A^3 c\ge1$ in Lemma~\ref{lem:barrier}. Using~\eqref{eq:v-sep} and~\eqref{eq:GH-linear}, choose $C_0>0$ large enough that for every $s\in S$,
\[
 W_s(x,y,t):=C_0\big(v(s)+v'(s)(x-s)\big)+A w(x-s,y,t)\le C_0(v(x)+|y|)
 \qquad\text{on }\partial B_\rho.
\]
Note that for $s\in[-\rho/16,\rho/16]$ and $(x,y,t)\in\overline B_\rho$, $(x-s,y,t)\in Q_{2\rho}$ and $|x|\le\rho$, so $W_s$ is well-defined and convex on $\overline B_\rho$ with $\mu_3[W_s]\ge A^3 c\,dX\ge dX=\mu_3[U]$. Comparison yields $W_s\le U$ on $\overline B_\rho$. Conversely, along each vertical chord parallel to the $t$-axis, $U$ equals $C_0(v(x)+|y|)$ at both boundary endpoints, so convexity in $t$ gives $U(x,y,t)\le C_0(v(x)+|y|)$ throughout $\overline B_\rho$. Evaluating at $x=s\in S$ gives
\begin{equation}\label{eq:corner-prop}
 U(s,0,t)=C_0 v(s),\qquad U(s,y,t)-U(s,0,t)\ge A|y| \qquad\big((s,y,t)\in B_\rho\big).
\end{equation}
In particular, $U$ is nondifferentiable along every segment $(\{s\}\times\{0\}\times(-\rho/2,\rho/2))$.

For $|t|\le\rho/8$, let $L_1=\operatorname{Lip}(U|_{B_{\rho/2}})$ and put $c_0=A/(4L_1)$. For all sufficiently small $r>0$ and every $x$ with $\operatorname{dist}(x,S)\le c_0 r$, picking $s\in S$ with $|x-s|\le c_0 r$ ensures $(x,\pm r,t),(s,\pm r,t)\in B_{\rho/3}\subset B_{\rho/2}$ and costs at most $4L_1|x-s|\le Ar$ in the second difference; hence~\eqref{eq:corner-prop} implies
\begin{align*}
 U(x,r,t)+U(x,-r,t)-2U(x,0,t)
 &\ge U(s,r,t)+U(s,-r,t)-2U(s,0,t)-4L_1|x-s|\\
 &\ge 2Ar-Ar=Ar.
\end{align*}
By Theorem~\ref{thm:endpoint} (with $k=n=3$, after rescaling $B_\rho$ to $B_2$), $U\in W^{2,1}_{\mathrm{loc}}(B_\rho)$. For a.e.\ $(x,t)$ with $\operatorname{dist}(x,S)\le c_0 r$ and $|t|\le\rho/8$, Sobolev slicing implies that $y\mapsto U(x,y,t)$ belongs to $W^{2,1}(-r,r)$. Integrating by parts against the tent function $(r-|y|)_+$ gives
\[
 \int_{-r}^r (r-|y|)U_{yy}(x,y,t)\,dy=U(x,r,t)+U(x,-r,t)-2U(x,0,t)\ge Ar.
\]
Since $0\le r-|y|\le r$ and $U_{yy}\ge0$, we have $\int_{-r}^r U_{yy}(x,y,t)\,dy\ge A$, and the subset where $U_{yy}\le A/(4r)$ contributes at most $(2r)\cdot\frac{A}{4r}=\frac{A}{2}$ (see Figure~\ref{fig:corner}). Integrating over $|t|\le\rho/8$ and $x\in S_{c_0 r}$ and applying~\eqref{eq:cantor-tube} and the shift bound~\eqref{eq:M-budget} (handling $c_0<1$ via $M(L_{c_0 r})\ge c_0 M(L_r)$) yields
\begin{equation}\label{eq:3d-tail}
 \int_{B_{\rho/3}\cap\{U_{yy}>A/(4r)\}}U_{yy}\,dX\ge\frac{A\rho}{8}|S_{c_0 r}|\ge c' M(L_r).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\node[anchor=west,text=MidnightBlue] at (-.45,3.97)
  {\textbf{A}\quad Fixed $t$ ($|t|\le\rho/8$)};
\foreach \x in {.6,1.2,2.6,3.2,4.65,5.25}
  {\fill[mist] (\x-.235,.28) rectangle (\x+.235,2.86);}
\draw[slate,->] (0,1.57) -- (6.15,1.57) node[right] {$x$};
\draw[slate,->] (0,.05) -- (0,3.02) node[above] {$y$};
\draw[slate,dashed] (0,.28)--(5.71,.28);
\draw[slate,dashed] (0,2.86)--(5.71,2.86);
\node[anchor=east] at (0,.28) {$-r$};
\node[anchor=east] at (0,2.86) {$r$};
\foreach \x in {.6,1.2,2.6,3.2,4.65,5.25}
  {\fill[lake] (\x,1.57) circle (2.1pt);}
\draw[ochre,very thick] (2.78,.28)--(2.78,2.86);
\foreach \y in {.28,1.57,2.86}{\fill[ochre] (2.78,\y) circle (1.5pt);}
\draw[slate] (2.55,1.5) -- (2.06,.98);
\node[slate] at (1.94,.85) {$s$};
\node[ochre,anchor=south] at (2.78,2.87) {$x'$};
\node[lake] at (2.89,-.1) {$|x'-s|\le c_0r$};
\end{scope}
\begin{scope}[shift={(7.52,0)}]
\node[anchor=west,text=MidnightBlue] at (-.45,3.97)
  {\textbf{B}\quad Testing the second difference};
\draw[slate,->] (0,.44) -- (6.01,.44) node[right] {$y$};
\draw[slate,->] (2.9,.32) -- (2.9,3.04);
\fill[amber] (.53,.44)--(2.9,2.42)--(5.27,.44)--cycle;
\draw[ochre,very thick] (0,.44)--(.53,.44)--(2.9,2.42)--(5.27,.44)--(5.8,.44);
\draw[slate,dashed] (.53,2.42)--(2.9,2.42);
\node[slate,anchor=east] at (.55,2.42) {$r$};
\foreach \x/\k in {.53/{-r},2.9/0,5.27/r}
  {\node[below] at (\x,.44) {$\k$};}
\node[ochre] at (2.9,1.12) {$(r-|y|)_+$};
\end{scope}
\end{tikzpicture}
\caption{Propagation of curvature from the Cantor set $S$ in Proposition~\ref{prop:tail-lower}. The green points denote sample elements of $S\times\{0\}$. A linear corner at $s$ forces a second difference of at least $Ar$ along every nearby vertical slice $x'$ with $|x'-s|\le c_0 r$. Integrating $U_{yy}$ against the tent $(r-|y|)_+$ recovers this difference, forcing at least $A/2$ units of curvature above threshold $A/(4r)$ on every such slice.}
\label{fig:corner}
\end{figure}

Now embed into $\mathbb R^n$ using coordinates $X=(x,y,t,z,\zeta)$ with $z\in\mathbb R^{k-3}$ and $\zeta\in\mathbb R^{n-k}$, and set $\widetilde U(X)=U(x,y,t)+\frac12|z|^2$ on $B_\rho^n$. Smooth mollifications $U^\eta=U*\phi_\eta^{(3)}$ in $\mathbb R^3$ give $\widetilde U^\eta(X)=U^\eta(x,y,t)+\frac12|z|^2$, for which $\sigma_k(D^2\widetilde U^\eta)=\det D^2U^\eta$ because the only potentially nonzero principal $k$-minor uses all three $(x,y,t)$ variables and all $k-3$ quadratic $z$ variables. Passing to the weak limit $\eta\downarrow0$ via weak continuity of both $\mu_k$ and $\mu_3$ gives $\mu_k[\widetilde U]=dX$ on $B_\rho^n$. Setting $u(X)=(2/\rho)^2\widetilde U(\rho X/2)$ gives a bounded convex solution of $\mu_k[u]=dX$ on $B_2^n$, with $D^2u\in L^1_{\mathrm{loc}}(B_2^n)$ by Theorem~\ref{thm:endpoint}. Restricting $(z,\zeta)$ to $B_{\rho/6}^{n-3}$ (so $\frac2\rho(x,y,t,z,\zeta)\in B_1^n$ whenever $(x,y,t)\in B_{\rho/3}^3$) and noting that $u_{22}\le|D^2u|_{\mathrm{op}}\le|D^2u|$ in Frobenius norm, \eqref{eq:3d-tail} yields the first inequality in~\eqref{eq:tail-lower} for small $r$ (absorbing the constant rescaling $2/\rho$ via~\eqref{eq:M-budget}).

Finally, define $E\subset B_{1/2}^n$ as the $(2/\rho)$-rescaled image of $(S\times\{0\})\times Q_{n-2}$, where $Q_{n-2}=[-\frac{\rho}{8\sqrt n},\frac{\rho}{8\sqrt n}]^{n-2}$ in the $(t,z,\zeta)$ coordinates. Since $\frac2\rho S\subset[-1/8,1/8]$ and $\frac2\rho Q_{n-2}$ has Euclidean diameter at most $1/2$, we have $E\subset B_{1/2}^n\cap\Sigma$, and every point of $E$ is a point of nondifferentiability of $u$. By~\eqref{eq:cantor-tube} and~\eqref{eq:M-budget}, $|E_r|\ge c_3 r M(L_r)$. Moreover, pushing forward the product measure $\omega\otimes\mathcal L^{n-2}\!\restriction_{Q_{n-2}}$ to $E$ and using~\eqref{eq:frostman}, every ball $B_r(X)$ has measure at most $C r^{n-2}\cdot r/M(L_r)=C g(r)$. Since $M(T+b)\ge e^{-b}M(T)$ and $n\ge3$ imply that $g(r)=r^{n-1}/M(L_r)$ is nondecreasing for small $r$ with $g(r)\le r^{n-2}\to0$ as $r\downarrow0$, the mass distribution principle yields $\mathcal H^g(E)>0$.
\end{proof}

\subsection{Sparse-scale concentration}\label{subsec:sharp-sparse}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
Fix $0<a<1/6$, and choose an increasing sequence $1<T_1<T_2<\cdots$ with $T_j\to\infty$ and $\ell(T_j/12)\ge 2^{5j}$. Set $t_j=T_j/6$, $m_j=2^{-3j}T_j^{-2}$, and define
\[
 \delta(T)=\sum_{j\ge1}\frac{2^{-j}}{T_j}\exp\big(-a(T-T_j)_+\big),\qquad
 M(T)=\max\left\{e^{-T},\ \sup_{j\ge1} m_j\exp\big(-(T-t_j)_+\big)\right\}.
\]
Both~\eqref{eq:delta-shift} and the shift inequality in~\eqref{eq:M-budget} hold term by term, $\delta$ is nonincreasing with $\int_0^\infty\delta(T)\,dT=\sum_{j\ge1}2^{-j}(1+(aT_j)^{-1})<\infty$, and $M$ is nonincreasing with $M(0)=1$ and $M(T)\to0$ as $T\to\infty$ (since $m_j\le 2^{-3j}$). For any $t\ge0$, splitting $[0,\infty)$ into $[0,t]$ and $(t+i,t+i+1]$ ($i\ge0$) and using $D(t+i+1)\le e^{6a(i+1)}D(t)$ with $6a<1$ gives
\[
 \int_0^\infty e^{-(T-t)_+}\,dD(T)\le D(t)+\sum_{i\ge0} e^{-i}D(t+i+1)\le C_a D(t).
\]
Retaining only the $j$th term of $\delta(3t_j)=\delta(T_j/2)$ gives $\delta(3t_j)\ge 2^{-j}T_j^{-1}$, hence $D(t_j)\le 2^{2j}T_j^2$ and $m_j D(t_j)\le 2^{-j}$. Summing over $j$ gives
\[
 \int_0^\infty M(T)\,dD(T)\le C_a\left(D(0)+\sum_{j\ge1}2^{-j}\right)<\infty,
\]
verifying~\eqref{eq:M-budget}.

Applying Proposition~\ref{prop:tail-lower} produces $u$ and $E$ satisfying~\eqref{eq:tail-lower}. Set $r_j=e^{-t_j}$ and $s_j=c_1/r_j$. For sufficiently large $j$, $r_j<r_1$ and $\log s_j=t_j+\log c_1\ge T_j/12$, while $M(L_{r_j})=M(t_j)\ge m_j$. Multiplying the first bound in~\eqref{eq:tail-lower} by $(\log s_j)^2\ell(\log s_j)$ yields, since $f\ge u_{22}$ in both operator and Frobenius norms,
\begin{align*}
 (\log s_j)^2\ell(\log s_j)\int_{B_1\cap\{f>s_j\}}f\,dX
 &\ge c_2\left(\frac{T_j}{12}\right)^2\ell\!\left(\frac{T_j}{12}\right)m_j\\
 &\ge \frac{c_2}{144}T_j^2\,2^{5j}\,2^{-3j}T_j^{-2}=\frac{c_2}{144}2^{2j}\longrightarrow\infty,
\end{align*}
proving~\eqref{eq:sharp-tail}. Since $\log(2+f)\ge\log s_j$ on $\{f>s_j\}$ and $\ell$ is nondecreasing, restricting the integral in~\eqref{eq:sharp-integral} to $\{f>s_j\}$ immediately gives~\eqref{eq:sharp-integral}. Likewise, $L_{r_j}=T_j/6>T_j/12$ and the second bound in~\eqref{eq:tail-lower} give $(|E_{r_j}|/r_j)L_{r_j}^2\ell(L_{r_j})\ge c 2^{2j}\to\infty$, proving~\eqref{eq:sharp-tube}.
\end{proof}

\section{Quantitative stability and failure of compactness at the endpoint}\label{sec:stability}

In this final section we prove Theorem~\ref{thm:stability} and Corollary~\ref{cor:besov}. Although the Hessians $A=D^2u$ and $B=D^2v$ need not commute, G\aa rding's hyperbolic-polynomial factorization controls their relative eigenvalues via the midpoint $k$-Hessian defect, yielding a cone sandwich in $\overline\Gamma_k$ that bounds both $|\log(T/U)|$ and $|A/T-B/U|$ in $L^2$. Conversely, single-scale smooth approximations of the Section~\ref{sec:sharpness} construction demonstrate optimality of the $L\log^p L$ rate for $p<2$ and failure of strong convergence at $p=2$.

\subsection{Stability below the endpoint via relative eigenvalues}\label{subsec:stab-upper}

We first isolate the $L^\infty$-controlled midpoint Hessian measure estimate.

\begin{lemma}[Midpoint Hessian comparison]\label{lem:midpoint}
Let $2\le k\le n$ and suppose $u,v\in C(B_2)\cap\Phi^k(B_2)$ satisfy $\|u\|_{L^\infty(B_2)},\|v\|_{L^\infty(B_2)}\le L$, with $\mu_k[u]=f\,dx$ and $\mu_k[v]=g\,dx$. For any smooth cutoff $0\le\chi\le1$ compactly supported in $B_{3/2}$,
\begin{equation}\label{eq:midpoint}
 \left|\int_{B_{3/2}}\chi\,d\mu_k\big[(u+v)/2\big]-\int_{B_{3/2}}\chi\frac{f+g}{2}\,dx\right|
 \le C(n,k,L,\chi)\|u-v\|_{L^\infty(B_{7/4})}.
\end{equation}
\end{lemma}

\begin{proof}
Mollify both functions on $B_{13/8}$ via $u^\delta=u*\phi_\delta$ and $v^\delta=v*\phi_\delta$ for $0<\delta<1/16$. For $t\in[0,1]$, convexity of the cone $\overline\Gamma_k$ ensures $w_t^\delta=(1-t)u^\delta+t v^\delta\in C^\infty(B_{13/8})\cap\Phi^k(B_{13/8})$, with $\|w_t^\delta\|_{L^\infty(B_{13/8})}\le L$. Differentiating $\psi_\delta(t)=\int_{B_{3/2}}\chi\sigma_k(D^2w_t^\delta)\,dx$ and integrating by parts twice using $\operatorname{div} T_{k-1}(D^2w_t^\delta)=0$ (Lemma~\ref{lem:newton}(ii)) gives
\[
 \psi_\delta'(t)=\int_{B_{3/2}}\chi\,T_{k-1}(D^2w_t^\delta):D^2(v^\delta-u^\delta)\,dx
 =\int_{B_{3/2}}(v^\delta-u^\delta)\,T_{k-1}(D^2w_t^\delta):D^2\chi\,dx.
\]
Since $0\preceq T_{k-1}(D^2w_t^\delta)\preceq(n-k+1)\sigma_{k-1}(D^2w_t^\delta)I$, Lemma~\ref{lem:newton}(iii) yields a uniform bound $\int_{\operatorname{supp}\chi}\sigma_{k-1}(D^2w_t^\delta)\,dx\le C(n,k,L,\chi)$ in $t$ and $\delta$. Comparing $\psi_\delta(1/2)$ with $\frac12(\psi_\delta(0)+\psi_\delta(1))$ yields
\[
 \left|\psi_\delta(1/2)-\frac{\psi_\delta(0)+\psi_\delta(1)}{2}\right|
 \le\tfrac12\sup_{t\in[0,1]}|\psi_\delta'(t)|
 \le C(n,k,L,\chi)\|u-v\|_{L^\infty(B_{7/4})}.
\]
Letting $\delta\downarrow0$ and using weak continuity of $\mu_k$ under uniform convergence~\cite[Theorem~1.1]{TW99} proves~\eqref{eq:midpoint}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}(i)--(ii) and Corollary~\ref{cor:besov}]
By Theorem~\ref{thm:endpoint}, $A=D^2u$ and $B=D^2v$ belong to $L^1_{\mathrm{loc}}(B_2;\operatorname{Sym}(n))$, and by Lemma~\ref{lem:matrix-density} they lie in $\Gamma_k$ with $\sigma_k(A)=f$ and $\sigma_k(B)=g$ a.e.\ in $B_2$. Set $a=f^{1/k}$, $b=g^{1/k}$, and consider the pointwise defect
\[
 D=\sigma_k\left(\frac{A+B}{2}\right)-\left(\frac{a+b}{2}\right)^k.
\]
By G\aa rding's concavity of $\sigma_k^{1/k}$ on $\overline\Gamma_k$, $D\ge0$ a.e. Since $(u+v)/2\in C(B_2)\cap\Phi^k(B_2)$ has absolutely continuous Hessian density $(A+B)/2$, Lemma~\ref{lem:matrix-density} identifies $\sigma_k((A+B)/2)$ with the absolutely continuous density of the positive measure $\mu_k[(u+v)/2]$. Fixing $0\le\chi\le1$ in $C_c^\infty(B_{3/2})$ with $\chi=1$ on $B_1$, we therefore have
\[
 \int_{B_1}D\,dx\le \int_{B_{3/2}}\chi\,d\mu_k\big[(u+v)/2\big]-\int_{B_{3/2}}\chi\left(\frac{a+b}{2}\right)^k dx.
\]
On $[\lambda,\Lambda]$, $(f+g)/2-((f^{1/k}+g^{1/k})/2)^k\le C(k,\lambda,\Lambda)|f-g|^2$, so Lemma~\ref{lem:midpoint} yields $\int_{B_1}D\,dx\le C\mathcal E$.

Fix a point $x\in B_1$ where $A,B\in\Gamma_k$, $\sigma_k(A)=a^k$, and $\sigma_k(B)=b^k$. Write $\widetilde A=A/a$ and $\widetilde B=B/b$, so $\sigma_k(\widetilde A)=\sigma_k(\widetilde B)=1$. By G\aa rding's hyperbolicity theorem, factor
\[
 \sigma_k(\widetilde A+t\widetilde B)=\sigma_k(\widetilde B)\prod_{i=1}^k(t+\xi_i)=\prod_{i=1}^k(t+\xi_i).
\]
Because $\widetilde A+t\widetilde B\in\Gamma_k$ for all $t\ge0$, all relative eigenvalues satisfy $\xi_i>0$, and evaluating at $t=0$ gives $\prod_{i=1}^k\xi_i=\sigma_k(\widetilde A)=1$. By homogeneity of $\sigma_k$,
\[
 2^k D=\sigma_k(a\widetilde A+b\widetilde B)-(a+b)^k
 =a^k\sigma_k\left(\widetilde A+\frac ba\widetilde B\right)-(a+b)^k
 =\prod_{i=1}^k(a\xi_i+b)-(a+b)^k.
\]
Expanding this product in powers $a^m b^{k-m}$, the coefficient difference of $a^m b^{k-m}$ is $e_m(\xi_1,\dots,\xi_k)-\binom km\ge0$ by the AM--GM inequality applied to the $\binom km$ products of $m$ distinct $\xi_i$'s (whose geometric mean is $(\prod_i\xi_i)^{m/k}=1$). Retaining the terms $m=1$ and $m=k-1$ (or taking half the common $m=1$ coefficient for each sum when $k=2$) and using $a,b\in[\lambda^{1/k},\Lambda^{1/k}]$ together with $\xi_i+\xi_i^{-1}-2=4\sinh^2(\frac12\log\xi_i)\ge(\log\xi_i)^2$ gives
\begin{equation}\label{eq:defect-rel}
 D\ge c(\lambda,\Lambda,k)\sum_{i=1}^k(\xi_i+\xi_i^{-1}-2)\ge c(\lambda,\Lambda,k)\sum_{i=1}^k|\log\xi_i|^2.
\end{equation}

Put $h=\max_{1\le i\le k}|\log\xi_i|$ and write $X\preceq_k Y$ if $Y-X\in\overline\Gamma_k$. As in the proof of Lemma~\ref{lem:newton}(i), since $e^h\ge\max_i\xi_i$ we have $\widetilde A\preceq_k e^h\widetilde B$; interchanging $\widetilde A$ and $\widetilde B$ replaces $\xi_i$ by $\xi_i^{-1}\le e^h$ and gives $e^{-h}\widetilde B\preceq_k\widetilde A$, so
\[
 e^{-h}\frac Bb\preceq_k\frac Aa\preceq_k e^h\frac Bb.
\]
Taking traces (as $\overline\Gamma_k\subset\overline\Gamma_1$) yields $e^{-h}U/b\le T/a\le e^h U/b$, whence
\[
 |\log T-\log U|\le h+\left|\log\frac ab\right|\le h+C(\lambda,\Lambda)|f-g|.
\]
Moreover, dividing the lower cone inequality by $T/a>0$ and using $aU/(bT)\ge e^{-h}$ gives
\[
 \frac AT-e^{-2h}\frac BU
 =\left(\frac AT-e^{-h}\frac{aU}{bT}\frac BU\right)+e^{-h}\left(\frac{aU}{bT}-e^{-h}\right)\frac BU\in\overline\Gamma_k,
\]
since both summands lie in the convex cone $\overline\Gamma_k$. For any matrix $M\in\overline\Gamma_k\subset\overline\Gamma_2$, $|M|\le\operatorname{tr} M$, so $|A/T-e^{-2h}B/U|\le 1-e^{-2h}$. Since $|B/U|\le1$, the triangle inequality gives
\[
 \left|\frac AT-\frac BU\right|\le 2(1-e^{-2h})\le 4h.
\]
Figure~\ref{fig:stability}(A) illustrates this cone-sandwich geometry. Squaring, using~\eqref{eq:defect-rel}, and integrating over $B_1$ establishes~\eqref{eq:normalized-stability}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.94cm,font=\small]
\begin{scope}[x=.94cm,y=.94cm]
\node[anchor=west,text=MidnightBlue] at (-.25,4.28)
  {\textbf{A}\quad Non-commuting cone sandwich};
\fill[softblue] (2.8,.80) -- (.40,3.62) -- (5.20,3.62) -- cycle;
\draw[slate,thick] (2.8,.80) -- (.40,3.62);
\draw[slate,thick] (2.8,.80) -- (5.20,3.62);
\node[slate,font=\scriptsize] at (4.92,3.78) {$\partial\Gamma_k$};
\fill[mist,opacity=.52] (2.8,.80) -- (1.667,2.68) -- (3.967,2.68) -- cycle;
\draw[MidnightBlue,thick] (.35,2.68) -- (5.25,2.68);
\node[MidnightBlue,font=\scriptsize,right] at (5.25,2.68) {$\operatorname{tr}=1$};
\draw[lake,thick,dashed] (2.8,.80) -- (1.10,3.62);
\draw[lake,thick,dashed] (2.8,.80) -- (4.55,3.62);
\draw[lake,very thick] (2.8,.80) -- (3.15,3.62);
\draw[ochre,very thick] (2.8,.80) -- (2.05,3.62);
\fill[lake] (3.033,2.68) circle (2.0pt);
\node[lake,font=\scriptsize,below right,fill=mist!65!white,fill opacity=.75,text opacity=1,inner sep=1pt] at (3.06,2.62) {$B/U$};
\fill[ochre] (2.300,2.68) circle (2.0pt);
\node[ochre,font=\scriptsize,below left,fill=mist!65!white,fill opacity=.75,text opacity=1,inner sep=1pt] at (2.26,2.62) {$A/T$};
\fill[lake] (3.10,3.22) circle (1.8pt);
\node[lake,font=\scriptsize,right] at (3.13,3.24) {$B/b$};
\fill[ochre] (2.16,3.20) circle (1.8pt);
\node[ochre,font=\scriptsize,left] at (2.12,3.22) {$A/a$};
\node[MidnightBlue,font=\scriptsize,align=center] at (2.80,.36)
  {$e^{-h}\tfrac Bb\preceq_k \tfrac Aa\preceq_k e^h\tfrac Bb$};
\end{scope}
\begin{scope}[shift={(6.75,0)},x=.94cm,y=.94cm]
\node[anchor=west,text=MidnightBlue] at (-.25,4.28)
  {\textbf{B}\quad High-curvature slab translation};
\fill[softblue!45] (2.65,2.28) circle (1.40);
\begin{scope}
\clip (2.65,2.28) circle (1.40);
\fill[amber,opacity=.72] (1.10,1.90) rectangle (4.20,2.20);
\draw[ochre,thick] (1.10,1.90) -- (4.20,1.90);
\draw[ochre,thick] (1.10,2.20) -- (4.20,2.20);
\fill[mist,opacity=.72] (1.10,2.60) rectangle (4.20,2.90);
\draw[lake,thick,dashed] (1.10,2.60) -- (4.20,2.60);
\draw[lake,thick,dashed] (1.10,2.90) -- (4.20,2.90);
\end{scope}
\draw[slate,thick] (2.65,2.28) circle (1.40);
\node[slate,font=\scriptsize] at (3.85,3.52) {$B_1$};
\node[ochre,font=\scriptsize,right] at (4.12,2.05) {$D'_N:\ |X_2|\le Cr$};
\node[lake,font=\scriptsize,right] at (4.04,2.75) {shifted ridge ($v_N$)};
\draw[->,MidnightBlue,very thick] (2.65,2.20) -- (2.65,2.60);
\node[MidnightBlue,font=\scriptsize,left] at (2.61,2.40) {$t_N e_2$};
\node[MidnightBlue,font=\scriptsize,align=center] at (2.65,.40)
  {$t_N\le\sqrt r\implies \|u_N-v_N\|_\infty\le C\sqrt r$,\\[-1pt]
   while $\int_{D'_N}|D^2u_N-D^2v_N|\ge cN^{-2}$};
\end{scope}
\end{tikzpicture}
\caption{Mechanisms of Theorem~\ref{thm:stability}. Panel~A depicts the G\aa rding cone sandwich $e^{-h}B/b\preceq_k A/a\preceq_k e^h B/b$, which forces $A/T-e^{-2h}B/U\in\overline\Gamma_k$ on the trace slice $\operatorname{tr}=1$ without assuming $A$ and $B$ commute. Panel~B shows the slab translation in Theorem~\ref{thm:stability}(iii): shifting by $t_N\in(0,\sqrt r]$ moves the high-curvature ridge of $u_N$ off $D'_N$ while changing the function uniformly by only $O(\sqrt r)$.}
\label{fig:stability}
\end{figure}

For~(ii), if $\mathcal E=0$, then~\eqref{eq:normalized-stability} gives $T=U$ and $A/T=B/U$ a.e., so $A=B$ a.e.\ on $B_1$. Assume now $0<\mathcal E\le 1/2$ and $0\le p<2$, and put $R=\max(T,U)$ and $W=|A/T-B/U|+|\log T-\log U|$. Without loss of generality let $T\ge U>0$, so $R=T$; using $1-U/T\le\log(T/U)$ gives $|T-U|\le R|\log T-\log U|$ and hence
\[
 |A-B|\le T\left|\frac AT-\frac BU\right|+|T-U|\left|\frac BU\right|\le RW.
\]
Also $|A-B|\le |A|+|B|\le T+U\le 2R$. For a threshold $t>1$ to be chosen, splitting $R=R^{1/2}R^{1/2}$ on $\{R\le t\}$ and applying Cauchy--Schwarz with~\eqref{eq:normalized-stability} and $\int_{B_1}R\,dx\le C$ gives
\[
 \int_{B_1\cap\{R\le t\}}\Phi_p(|A-B|)\,dx
 \le\log^p(2+2t)\int_{B_1\cap\{R\le t\}}RW\,dx
 \le C\sqrt{t\mathcal E}\log^p(2+2t).
\]
On $\{R>t\}$, since $2R>2t$ and $p-2<0$, we have $\Phi_p(|A-B|)\le\Phi_p(2R)\le\Phi_2(2R)\log^{p-2}(2+t)$. Because $R\le T+U$ and Theorem~\ref{thm:endpoint} (via Lemma~\ref{lem:entropy} or $|A|\le T\le\sqrt n|A|$) gives $\int_{B_1}\Phi_2(T+U)\,dx\le C$, we obtain
\[
 \int_{B_1}\Phi_p(|A-B|)\,dx\le C\sqrt{t\mathcal E}\log^p(2+2t)+C[\log(2+t)]^{p-2}.
\]
Setting $t=\mathcal E^{-1/2}\ge\sqrt2$ makes $\sqrt{t\mathcal E}=\mathcal E^{1/4}$ and $\log(2+\mathcal E^{-1/2})\ge\frac12\log(2+\mathcal E^{-1})$ (as $2+\mathcal E^{-1/2}\ge(2+\mathcal E^{-1})^{1/2}$ for $\mathcal E\le 1/2$), yielding~\eqref{eq:strong-stability}.

Finally, for Corollary~\ref{cor:besov}, if $u$ satisfies~\eqref{eq:hypotheses} with constant density and $|h|<1/16$, then $v=u(\cdot+h)$ satisfies~\eqref{eq:hypotheses} on $B_{31/16}\supset\overline B_{7/4}$ with the same constant density and uniform Lipschitz bound $L_0$ on $B_{29/16}\subset B_{31/16}$, so $\mathcal E=\|u-v\|_{L^\infty(B_{7/4})}\le L_0|h|$. Applying~\eqref{eq:normalized-stability} gives the stated $L^2$ difference bound on $B_1$, while $\log T\in L^2(B_1)$ (since $T\ge c_\lambda>0$ and $T\in L^1(B_1)$) and $|A/T|\le1\in L^2(B_1)$; rescaling on arbitrary $B_{2r}(x_0)\Subset B_2$ places both quantities locally in $B^{1/2}_{2,\infty}(B_2)$.
\end{proof}

\subsection{Optimality of the modulus and failure of strong convergence}\label{subsec:stab-sharp}

\begin{proof}[Proof of Theorem~\ref{thm:stability}(iii)]
Fix $0<a<1/6$, and for an integer $N\ge1$ define the single-scale profiles
\[
 \delta_N(T)=e^{-aT}+N^{-1}e^{-a(T-N)_+},\qquad
 M_N(T)=\max\big\{e^{-T},\ N^{-2}e^{-(T-N/6)_+}\big\}.
\]
Both~\eqref{eq:delta-shift} and the shift inequality in~\eqref{eq:M-budget} hold uniformly, with $1\le\delta_N(0)\le2$ and $\int_0^\infty\delta_N(T)\,dT\le 1+2/a=C_a$. Putting $D_N(T)=\delta_N(3T)^{-2}$, we have $D_N(0)\le1$ and $D_N(N/6)=\delta_N(N/2)^{-2}\le N^2$. Integrating the two terms of $M_N$ separately as in the proof of Theorem~\ref{thm:sharpness} gives $\int_0^\infty M_N\,dD_N\le C_a$. Consequently, in Lemmas~\ref{lem:cantor}--\ref{lem:barrier} and Proposition~\ref{prop:tail-lower}, the radius $\rho$, the constants $A,C_0$, and the uniform bound on $U_N$ (and hence its interior Lipschitz bound $\operatorname{Lip}(U_N|_{B_{\rho/2}})$ and $c_0=A/(4L_1)$) are all independent of $N$.

Set $r=e^{-N/6}$, so $M_N(L_r)\ge N^{-2}$. Let $\varphi_N\in C^\infty(\partial B_\rho)$ satisfy $\|\varphi_N-C_0(v_N(x)+|y|)\|_{L^\infty(\partial B_\rho)}\le r^2$, and let $U_N^{\mathrm{sm}}$ be the smooth convex solution of $\det D^2 U_N^{\mathrm{sm}}=1$ on $B_\rho$ with $U_N^{\mathrm{sm}}|_{\partial B_\rho}=\varphi_N$; existence follows from Trudinger~\cite[Theorem~1.1]{Tru95} together with interior Schauder estimates. By the Alexandrov comparison principle, $\|U_N^{\mathrm{sm}}-U_N\|_{L^\infty(B_\rho)}\le r^2$. For large $N$, the second difference at step $r$ in the proof of~\eqref{eq:3d-tail} loses at most $4r^2$, leaving at least $Ar-4r^2\ge Ar/2$. Extending $U_N^{\mathrm{sm}}$ to $\mathbb R^n$ via $\widetilde U_N^{\mathrm{sm}}(X)=U_N^{\mathrm{sm}}(x,y,t)+\frac12|z|^2$ and rescaling by $u_N(X)=b^{-2}\widetilde U_N^{\mathrm{sm}}(bX)$ with $b=2\rho/5$ produces smooth convex solutions $u_N$ of $\sigma_k(D^2u_N)=1$ on $B_{5/2}^n$ that are uniformly bounded on $\overline B_{5/2}$. Since $B_{\rho/3}^3$ scales to $B_{5/6}^3\Subset B_1^3$, retaining $|y|\le r$ (which scales to $|X_2|\le Cr$) in the proof of~\eqref{eq:3d-tail} gives fixed constants $c,C>0$ independent of $N$ such that
\begin{equation}\label{eq:slab-lower}
 \int_{D_N'\cap\{|D^2u_N|>c/r\}}|D^2u_N|\,dX\ge c N^{-2},\qquad
 D_N'=\{X\in B_1:|X_2|\le C r\}.
\end{equation}

By uniform boundedness and convexity of $u_N$ on $B_{5/2}$, we may pass to a subsequence $\{u_{N_j}\}$ converging uniformly on $\overline B_2$ to a bounded convex function $u$, which solves $\mu_k[u]=dx$ by weak continuity~\cite[Theorem~1.1]{TW99}. Along this subsequence, taking $s=c/r=c e^{N/6}$ gives $\log s\ge N/12$ for large $N$, so~\eqref{eq:slab-lower} yields~\eqref{eq:cp-weak}:
\[
 \log^2(c/r)\int_{B_1\cap\{H_N>c/r\}}H_N\,dX\ge\frac{c}{144}>0.
\]
Moreover, on $D_N'\cap\{H_N>c/r\}$ we have $\Phi_2(H_N)\ge H_N\log^2(c/r)\ge c_0'>0$ uniformly in large $N$. For any fixed $s>0$, all sufficiently large $N$ satisfy $c/r>s$, giving~\eqref{eq:cp-tail} by monotonicity. To deduce~\eqref{eq:cp-fail}, note that $|D'_{N_j}|\le C r_j\to0$ while $\Phi_2(|D^2u|)\in L^1(B_1)$ by Theorem~\ref{thm:endpoint}, so $\int_{D'_{N_j}}\Phi_2(|D^2u|)\,dX\to0$. Using $\Phi_2(a+b)\le 8(\Phi_2(a)+\Phi_2(b))$ for $a,b\ge0$ (as $2+2\max(a,b)\le(2+\max(a,b))^2$) with $a=|D^2u_{N_j}-D^2u|$ and $b=|D^2u|$ gives
\[
 c_0'\le\int_{D'_{N_j}}\Phi_2(|D^2u_{N_j}|)\,dX
 \le 8\int_{B_1}\Phi_2(|D^2u_{N_j}-D^2u|)\,dX+8\int_{D'_{N_j}}\Phi_2(|D^2u|)\,dX,
\]
which implies~\eqref{eq:cp-fail}.

Finally, as illustrated in Figure~\ref{fig:stability}(B), apply Tonelli's theorem to the slab shift in $X_2$:
\begin{align*}
 \int_0^{\sqrt r}\int_{D_N'}|D^2u_N(X+te_2)|\,dX\,dt
 &\le \int_{B_2}|D^2u_N(Y)|\left(\int_0^{\sqrt r}\mathbf 1_{\{|Y_2-t|\le Cr\}}\,dt\right)dY\\
 &\le 2Cr\int_{B_2}|D^2u_N|\,dY\le C'r,
\end{align*}
since convexity and uniform boundedness on $B_{5/2}$ bound $\int_{B_2}|D^2u_N|\le\int_{B_2}\Delta u_N\le C$. Thus we can choose $t_N\in(0,\sqrt r)$ such that $v_N=u_N(\cdot+t_N e_2)$ satisfies $\int_{D_N'}|D^2v_N|\,dX\le C'\sqrt r$. On $E_N=D_N'\cap\{|D^2u_N|>c/r\}$, for large $N$ we have $\int_{E_N}|D^2u_N-D^2v_N|\,dX\ge cN^{-2}-C'\sqrt r\ge \frac c2 N^{-2}$. Since $|E_N|\le C r$, the subset of $E_N$ where $|D^2u_N-D^2v_N|\le r^{-1/2}$ contributes at most $C r\cdot r^{-1/2}=C\sqrt r\ll N^{-2}$. On the complement, $|D^2u_N-D^2v_N|>r^{-1/2}=e^{N/12}$, so for every $0\le p\le2$,
\[
 \int_{B_1}\Phi_p(|D^2u_N-D^2v_N|)\,dX\ge \frac c4 N^{-2}\log^p(2+e^{N/12})\ge c_p N^{p-2}.
\]
Because the Hessian difference integral is positive, $\mathcal E_N=\|u_N-v_N\|_{L^\infty(B_{7/4})}>0$; meanwhile the uniform interior Lipschitz bound on $B_{15/8}$ gives $\mathcal E_N\le C t_N\le C\sqrt r=C e^{-N/12}$, so $\log(2+\mathcal E_N^{-1})\ge cN$. Since $p-2\le0$, passing to the relabeled subsequence establishes~\eqref{eq:cp-optimal}.
\end{proof}

\end{document}